\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.11in,headheight=14pt]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{shapes.geometric,decorations.pathreplacing}
\definecolor{ink}{RGB}{34,59,81}
\definecolor{teal}{RGB}{8,98,99}
\definecolor{rust}{RGB}{141,60,25}

\tikzset{
  edge line/.style={draw=ink,line width=.62pt,line cap=round,line join=round},
  new edge/.style={edge line,draw=teal,line width=.9pt},
  bridge/.style={edge line,draw=rust,line width=.85pt,
                 dash pattern=on 2.1pt off 1.5pt},
  point/.style={circle,draw=ink,fill=ink,inner sep=0pt,minimum size=4.5pt},
  open point/.style={point,fill=white,line width=.65pt,minimum size=5.3pt},
  label text/.style={font=\footnotesize,text=ink,inner sep=2pt},
  mark set/.style={ellipse,draw=teal,line width=.65pt,fill=teal!5,
                   inner sep=1pt},
  region/.style={draw=ink!65,line width=.55pt,rounded corners=4pt}
}

\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Logarithmic asymptotics for the number of graphs determined by their spectrum}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{problem}{Problem}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\wh}{\widehat}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Res}{Res}
\allowdisplaybreaks[2]
\title[Logarithmic asymptotics for graphs determined by their spectrum]{Logarithmic asymptotics for the number of graphs determined by their spectrum}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[W.~Wang]{Wei Wang}
\address{School of Mathematics and Statistics, Xi'an Jiaotong University, Xi'an 710049, P. R. China}
\email{wang\_weiw@xjtu.edu.cn}


\begin{document}
\begin{abstract}
We prove that at least $2^{\binom N2-O(N^2/\sqrt{\log N})}$ unlabelled graphs on $N$ vertices are determined by their adjacency spectrum. This establishes a logarithmic form of Haemers' conjecture.
\end{abstract}
\maketitle

\section{Introduction}

The adjacency spectrum of a graph records the number of closed
walks of every length. Indeed, if $X$ is the adjacency matrix,
the number of closed walks of length $j$ is $\tr X^j$.
Conversely, for a graph of order $N$, Newton's identities recover
the characteristic polynomial from $\tr X,\ldots,\tr X^N$.
How often do these counts determine the graph up to isomorphism?

All graphs are finite, simple and undirected. The \emph{order}
of a graph is its number of vertices. We write $P_j$ and $K_j$
for the path and the complete graph on $j$ vertices, respectively.
The length of a walk is its number of edges, counted with
multiplicity. The \emph{spectrum} of a graph is the multiset of
eigenvalues of its adjacency matrix. Graphs with the same spectrum
are \emph{cospectral}. A \emph{cospectral mate} is a nonisomorphic
cospectral graph. A graph is \emph{determined by its spectrum} (DS)
if it has no cospectral mate. We write $a_N$ for the number of
unlabelled graphs on $N$ vertices and $D_N$ for the number of
these graphs that are DS.

In the context of molecular orbital theory, G\"unthard and Primas
\cite[p.~1651, footnote~16]{GP} conjectured in 1956 that,
subject to what they called trivial restrictions, a graph could
be recovered from its spectrum. Collatz and Sinogowitz
\cite[Table~II]{CS} exhibited two nonisomorphic cospectral trees
on eight vertices in 1957. In 1973 Schwenk
\cite[Theorem~8]{Schwenk} proved that almost every tree has a
cospectral mate. His method of exchanging rooted trees also
applies to sparse random graphs. For each fixed
$\lambda>1$, the largest component of $G(n,\lambda/n)$ has a
cospectral mate with probability tending to one
\cite[Theorem~1.1(1)]{VBVW}. Here $G(n,p)$ denotes the random
graph on $n$ labelled vertices in which the edges occur
independently with probability $p$. For general graphs, Godsil
and McKay \cite[Section~2]{GM} used switching to construct large
families of cospectral pairs.

The enumerations for general graphs suggest a different picture.
Haemers and Spence \cite[Section~5]{HS} enumerated graphs through
order eleven. In the corrected and extended counts of Brouwer
and Spence \cite[Section~2]{BS}, the proportion of unlabelled
graphs with a cospectral mate rises to $21.33\%$ at order ten,
then falls to $21.13\%$ at order eleven and $18.82\%$ at order
twelve. In 2003 van Dam and Haemers \cite[p.~242]{DH03} favoured
the possibility that this proportion tends to zero. Their later
survey \cite{DH09} gave further evidence against convergence to
one. In 2009 Brouwer and Spence \cite[Section~1]{BS} explicitly
attributed the conjecture below to Haemers. DeVos \cite{DeVos}
recorded the question in 2013, and Haemers \cite[p.~43]{Haemers}
stated the conjecture in 2016. Vu \cite[p.~194]{Vu} raised the
graph version of a related random matrix conjecture. For further
historical background, see Koval and Kwan \cite[Remark~1.3]{KK}.

\begin{conjecture}[Haemers' conjecture]\label{conj:haemers}
The proportion of unlabelled graphs on $N$ vertices that are
determined by their adjacency spectrum tends to one as $N\to\infty$.
\end{conjecture}

Conjecture~\ref{conj:haemers} asserts that $D_N/a_N\to1$.
Even the order of magnitude of $\log D_N$ has been difficult
to determine. Every disjoint union of cliques is DS
\cite[Proposition~6]{DH03}, so each partition of $N$ gives a
different DS graph. In particular, choosing any subset of
$\{2,\ldots,\lfloor\sqrt N\rfloor\}$ as parts and filling the
remainder with ones gives $\log D_N\gg\sqrt N$.
Koval and Kwan \cite[Theorem~1.4]{KK} obtained
$D_N\ge\exp(cN)$ for an absolute constant $c>0$ by combining
cliques with line graphs of graphs consisting of a cycle with
leaves attached. 

At the other end of the range, the elementary bounds
\[
        2^{\binom N2}/N!\le a_N\le 2^{\binom N2}
\]
give $\log_2 a_N\sim N^2/2$. This suggests asking how much of
the conjecture can be proved on the scale of logarithms.

\begin{problem}[Logarithmic form of Haemers' conjecture]\label{prob:log}
Is $\log D_N\sim\log a_N$ as $N\to\infty$?
\end{problem}

We answer Problem~\ref{prob:log} affirmatively. Logarithms without a subscript are natural. Asymptotic notation ($\sim$, $\ll$, $\gg$, $\asymp$, $\Omega$, $\Theta$) follows standard conventions, with implicit constants independent of the graph order. In particular, we write $p=N^{\Theta(1)}$ if $N^a\le p\le N^b$ for some fixed $0<a\le b$. We write $\E$ for expectation. An event holds \emph{with high probability} if its probability tends to one as the order tends to infinity.

\begin{theorem}\label{thm:count}
There is an absolute constant $C>0$ such that, for all sufficiently
large $N$,
\[
                  \log_2 D_N\ge \binom N2-
                      C\,\frac{N^2}{\sqrt{\log N}}.
\]
\end{theorem}

Koval and Kwan \cite[Section~1.1]{KK} also asked for lower
bounds on the number of distinct spectra of graphs of order $N$.
The connection with binary determinants discussed there and in
\cite[Section~1]{Shitov} gives a lower bound of
$\exp(\Omega(N\log N))$. Indeed, for $n=\lfloor N/2\rfloor$,
Shitov \cite[Theorem~1]{Shitov} obtains at least
$\exp(\Omega(n\log n))$ distinct \emph{nonnegative} determinants
of $n\times n$ binary matrices. For such a matrix $B$, the
bipartite graph with adjacency matrix
$\left(\begin{smallmatrix}0&B\\ B^T&0\end{smallmatrix}\right)$
has determinant $(-1)^n(\det B)^2$. The chosen values thus give
distinct characteristic polynomials. For odd $N$, adding an
isolated vertex multiplies each polynomial by $t$, preserving
distinctness. Theorem~\ref{thm:count} now gives the logarithmic
asymptotics for the number of spectra as well, since this number
lies between $D_N$ and $a_N$.

The gap between Problem~\ref{prob:log} and
Conjecture~\ref{conj:haemers} is visible in our construction.
Every graph it produces has two adjacent vertices with the same closed neighbourhood. Deleting one and distinguishing
the other leaves enough information to reconstruct the graph.
Thus our construction gives at most $(N-1)a_{N-1}$ graphs. The
upper bound in \cite[Lemma~2.3.2]{GR} and the elementary lower
bound above give $a_N\sim 2^{\binom N2}/N!$. Hence the proportion
of graphs obtained is $O(N^2 2^{-N})$. The same estimate for
$a_N$ gives $\sum_{j<N}a_j=o(a_N)$, so counting graphs of order
at most $N$, as in \cite[p.~43, footnote~1]{Haemers}, gives
an equivalent formulation of Conjecture~\ref{conj:haemers}.

\subsection{From closed walks to walks between sets}

The \emph{generalized spectrum} of a graph is the ordered pair
consisting of its spectrum and that of its complement.
A \emph{generalized cospectral mate} is a nonisomorphic graph
with the same generalized spectrum. The matrix determinant lemma quantifies the contribution of the complement. Let $X$ be the adjacency matrix of a graph on $m$ vertices and $\one$ the all-ones vector. Then
\[
 \frac{\det(tI+I+X-\one\one^T)}{\det(tI+I+X)}
 =1-\one^T((t+1)I+X)^{-1}\one .
\]
Expanding at infinity recovers the total number of walks of each
length. By the corollary of Johnson and Newman
\cite[pp.~101--102]{JN}, two graphs have the same generalized
spectrum if and only if their adjacency matrices are orthogonally
similar via a matrix fixing $\one$. Consider the \emph{walk matrix}
\[
             W=[\one,X\one,\ldots,X^{m-1}\one].
\]
When $W$ is nonsingular, Wang and Xu
\cite[Theorem~2.6]{WXa} showed that the graph is determined
by its generalized spectrum if and only if every orthogonal
matrix fixing $\one$ and conjugating $X$ to an adjacency matrix
is a permutation matrix. They gave a sufficient arithmetic
condition \cite[Theorem~4.1]{WXa} and an exclusion algorithm
\cite[Section~4]{WXb} for a particular family of such graphs.
Wang \cite[Theorem~1.1]{Wang} proved that a graph
is determined by its generalized spectrum if
$2^{-\lfloor m/2\rfloor}|\det W|$ is an odd squarefree integer.
See Wang and Wang \cite{WW} for an algorithm for finding
generalized cospectral mates of graphs with $\rank W\ge m-1$,
and Lvov and Van Werde \cite[Section~3.1]{LVW} for a description
of the cokernel $\Z^m/W\Z^m$ as a $\Z[t]$-module, with $t$
acting by $X$.

O'Rourke and Touri \cite[Theorem~1.4]{OT} proved that $W$ has
full rank over $\Q$ with high probability for $G(m,1/2)$.
In a recent preprint, Xiang \cite[Theorem~1.1]{Xiang} proves
that $G(m,1/2)$ is determined by its generalized spectrum with
high probability. The distinction between the two spectra matters
even for trees. Lin et al.\ \cite[Theorem~2]{LATWZ} give an
infinite family of trees of diameter three that are determined by
their generalized spectrum and have ordinary cospectral mates.

For a rational orthogonal matrix $Q$, its \emph{level} is the
least positive integer $l$ such that $lQ$ is integral, and its
\emph{height} is the largest denominator of an entry in lowest
terms. Fix $0<p<1$ and let $X$ be the adjacency matrix of
$G(m,p)$. Wang and Zhao \cite[Theorem~1.6]{WZ} showed that, for
each fixed integer $l\ge2$, with high probability no cospectral
mate has adjacency matrix $Q^TXQ$ for such a $Q$ of level
dividing $l$. Zhao \cite[Theorem~1.2]{Zhao} proved the analogous
exclusion for height at most $h=h(m)$ whenever
$h=o((m/\log m)^{1/10})$. Without the spectrum of the complement
we need another way to recover walk counts.

There is also an arithmetic obstacle to using $W$ directly.
Its columns cannot generate $\Z^m$ for $m>1$. Indeed, over
the two-element field $\F_2$ we have
$\rank_{\F_2}W\le\lceil m/2\rceil$ by
\cite[Lemma~14]{Wang13} and \cite[Theorem~1]{Wang21}.
For odd $j$, the integer $\one^TX^j\one$ is even, since it
equals $v^TXv$ with $v=X^{(j-1)/2}\one$, and $X$ is symmetric
with zero diagonal. For $j=2i>0$ it has the same parity as
$\one^TX^i\one$. Thus only the first diagonal entry of $W^TW$
can be nonzero modulo two. Over $\F_2$ we obtain
$2\rank W-m\le\rank(W^TW)\le1$.

We use a bounded number of vertex sets in place of the whole
vertex set. Let $Y$ have their indicator vectors as columns.
The entries of $Y^TX^jY$ count walks of length $j$ between
specified sets. For a single set, this construction appears in Godsil's
work on controllable subsets \cite[Sections~1--3]{Godsil}.
For pairwise disjoint sets, see also Wang and Zhao
\cite[Eq.~(3)]{WZmulti}.
These counts give all inner products between the columns of
the matrices $X^jY$. If the columns generate $\Z^m$, equality
of these counts in two graphs of order $m$ gives an integral
orthogonal map taking each walk vector to its counterpart.
Taking entrywise absolute values then gives an isomorphism.

Lu \cite[Theorem~1.1]{Lu} proves a related generation result
for $G(m,1/2)$ using all products of $X$ and the degree matrix
$\diag(X\one)$ applied to $\one$. Lu's reconstruction argument
\cite[Theorem~A.8 and Corollary~S4.4]{Lu} also uses integral
generation on just one side. Here we use powers of $X$ alone
and start from several set indicators.

\subsection{Outline of the proof}

We first construct at least $2^{\binom m2-O(m^{7/4})}$ graphs
of order $m$ with a fixed number of distinguished sets, counted
up to isomorphisms preserving the sets in order. In each graph
the walk vectors generate $\Z^m$ and both $\det(I+X)$ and
$\det(I-X)$ have absolute value one.

The two determinant conditions are easiest to impose on a
slightly smaller graph. We enlarge it by adding disjoint
three-vertex paths. One endpoint of each path can be joined
arbitrarily to the old graph and to the chosen endpoints of
the other paths without changing the absolute values of the
determinants. Choosing these edges at random lets us bound the
dimensions of eigenspaces simultaneously in all characteristics.
We can then choose the sets so that the walk vectors span modulo
every prime, which gives integral generation.

The second part turns walks between sets into closed walks.
We attach a smaller graph to the specified sets and forget
the sets. The challenge is to recover all their walk counts
from the characteristic polynomial of the resulting graph.
There are two difficulties.

First, consider two graphs built using the same attachment.
Schur complementation expresses the characteristic polynomial
in terms of a determinant with one variable per set. Its
constant, linear and quadratic coefficients would suffice to
recover the walk counts. In an actual graph, however, the
variables are rational functions of a single spectral parameter.
We choose their poles to restrict possible coincidences and
then vary a scalar to separate almost all the remaining inputs.
With $R$ vertices available for this purpose, the interpolation
argument requires $\exp(O(N^2/R))$ scalar values and the
construction supplies $\exp(\Omega(R\log N))$. Balancing these
quantities explains the scale $R\asymp N/\sqrt{\log N}$.

Second, an arbitrary cospectral graph comes with no specified
sets and no reason to exhibit the attachment. We use cliques
of different orders to locate the vertices at which the parts
are joined. The multiplicity of $-1$ and the product of the
nonzero eigenvalues of the shifted adjacency matrix force
repeated columns. Eigenvalues near the clique orders then give
samples of a resolvent from which we recover short walk counts
exactly. These counts identify the structure of the attachment.
The remaining spectral information determines the parameters
of the rational functions.

Both difficulties already arise when the attachment is a path
on three vertices. In Figure~\ref{fig:failure} two different
inputs give the same spectrum. In Figure~\ref{fig:leaf} the spectrum uniquely determines
the marked input for the attachment shown on the left,
yet the cospectral graph on the right admits no such
attachment.

\subsection{Organization}

Section~\ref{sec:reduction} reduces Theorem~\ref{thm:count} to
two propositions. Sections~\ref{sec:units} and~\ref{sec:walks}
establish the determinant conditions and integral generation.
Section~\ref{sec:sep} proves the estimate for rational substitutions.
Sections~\ref{sec:read} and~\ref{sec:cells} explain what can be
recovered from the spectrum and from short walks, respectively.
Section~\ref{sec:assembly} constructs the required rational
functions and completes the proof.

\subsection{Lean formalization}

We have fully formalized Theorem~\ref{thm:count} in Lean~4 with Mathlib.\footnote{Source code: \url{https://github.com/QuanyuTang-alt/connected-ds-lower-bound-lean}.} The formal proof is implemented as \texttt{ConnectedDS.main} in \href{https://github.com/QuanyuTang-alt/connected-ds-lower-bound-lean/blob/ccf2def05893596a6c68e85e6a819b40f9d79b9b/Solution.lean}{\texttt{Solution.lean}}.

\subsection{Statement on AI usage}

The authors acknowledge the use of AI tools during the preparation of this work. The proofs were developed through extended, iterative discussions with GPT-5.5 Pro, GPT-5.6 Pro, and GPT-6 Pro. Subsequently, GPT-6.3 Astra Pro assisted in simplifying the proofs and preparing an initial draft of the manuscript. Gemini Helium was used to refine the language and style of the manuscript. Codex assisted with the Lean~4 formalization of Theorem~\ref{thm:count}.

\section{Reduction to two constructions}\label{sec:reduction}

We identify a graph with its adjacency matrix $X$ and write
$V(X)$ for its vertex set. For $U\subseteq V(X)$ let $X-U$
denote the induced graph on $V(X)\setminus U$, with $X-v$
short for $X-\{v\}$. For a matrix $A$ and index sets $U,V$, we write $A[U,V]$
or $A_{UV}$ for the submatrix with rows indexed by $U$
and columns indexed by $V$. A graph with $k$ \emph{marks}
is a pair $(X,Y)$, where the columns $Y_1,\ldots,Y_k$ of $Y$
are indicators of an ordered list of vertex sets of $X$.
We also write $Y_i$ for the sets themselves, which may be empty,
repeated or overlapping. Isomorphisms preserve the marks in order.
For $X$ of order $m$ put
\[
 f_X(t)=\det(tI-X),\qquad
 R_{X,Y}(t)=Y^T(tI-X)^{-1}Y
           =\sum_{j\ge0}Y^TX^jY\,t^{-j-1}.
\]
We call $R_{X,Y}$ the \emph{marked resolvent}, the columns of
$X^jY$ the \emph{walk vectors} of length $j$, and $Y^TX^jY$ the
\emph{marked moment} of order $j$. Its $(a,b)$ entry counts walks
from $Y_a$ to $Y_b$. The zeroth moment records intersection sizes.
We use $f_X$ and $R_{X,Y}$ also for other square matrices and
compatible lists of columns. All rational function identities are
over $\Q(t)$ unless otherwise stated. At a removable singularity
we use the value of the regular extension.

We write $|X|$ for the order of a graph, $\one_S$ for a set
indicator, $\ind{E}$ for the scalar indicator of a condition $E$
and $e_i$ for a coordinate column. Indicators are extended by zero
in larger graphs. We use $[n]=\{1,\ldots,n\}$.
We also use $\diag(v_1,\ldots,v_k)$ for $\diag(v)$ when
$v=(v_1,\ldots,v_k)^T$. Norms without subscripts are Euclidean or the
induced operator norms. The infinity norm is the maximum absolute
coordinate for vectors and the maximum absolute row sum for
matrices. We write $\F_q$ for the field of order $q$ and
$\overline{\F}_p$ for an algebraic closure of $\F_p$.
A binary matrix has entries in $\{0,1\}$. Bit lengths are measured in binary. The bit length of a
rational number is the sum of the bit lengths of its
numerator and denominator in lowest terms.

\subsection{What the marked moments determine}

We say that the walks from $Y$ generate $\Z^m$ if
\begin{equation}\label{eq:generate}
       \sum_{j\ge0}X^jY\Z^k=\Z^m .
\end{equation}
By the Cayley--Hamilton theorem, the powers $0,\ldots,m-1$
suffice. For a single vector, Godsil
\cite[Theorem~3.1 and Corollary~3.2]{Godsil} relates equality
of scalar walk generating functions to orthogonal similarity
when the walk vectors span the real space. Compare also
\cite[Corollary~S4.4]{Lu} for products of the adjacency and
degree matrices. The following lemma uses several sets and
requires integral generation only for the first graph.

\begin{lemma}\label{lem:gram}
Let $(X,Y)$ and $(X',Y')$ be graphs of order $m$ with $k$ marks
each. Suppose the walks from $Y$ generate $\Z^m$. If $R_{X,Y}=R_{X',Y'}$, there is an isomorphism
from $(X,Y)$ to $(X',Y')$.
\end{lemma}

\begin{proof}
The inner product of the $a$th column of $X^iY$ with the $b$th
column of $X^jY$ is the $(a,b)$ entry of $Y^TX^{i+j}Y$. Thus the
two lists of walk columns have the same Gram matrix. Sending each
column to its counterpart respects all real linear relations,
as one sees by taking squared norms. This defines an orthogonal
map $V$ on $\R^m$, with $VY=Y'$ and $VX=X'V$. By
\eqref{eq:generate}, $V\Z^m\subseteq\Z^m$. Every column of $V$
is an integral unit vector, so $V$ is a signed permutation.
Taking entrywise absolute values in $VXV^T=X'$ and $VY=Y'$
gives the required permutation.
\end{proof}

Before we know the full resolvent, we shall have access to the data
\begin{equation}\label{eq:data}
 \mathcal D(X,Y)=
 \big(f_X(-1),f_X(1),Y^TY,Y^TXY,Y^TX^2Y\big).
\end{equation}
Let $e(X)$ be the number of edges of $X$, and let
$\lambda_1(X)\ge\cdots\ge\lambda_m(X)$ denote its eigenvalues
with multiplicity. As $m\to\infty$, we will require
\begin{equation}\label{eq:dense}
 2e(X)\sim m^2/2,\qquad
 \lambda_1(X)\sim m/2,\qquad
 \max_{j\ge2}|\lambda_j(X)|=O(m^{3/5}),\qquad
 |f_X(-1)|=1 .
\end{equation}

\begin{proposition}\label{prop:core}
For some fixed $k$ and every sufficiently large $m$, there are
families $\B\subseteq\A$ of isomorphism types of graphs of order
$m$ with $k$ marks such that
\[
      \log_2|\B|\ge\binom m2-O(m^{7/4}),\qquad
      |\A|\le e^{O(m)}|\B|.
\]
Membership in $\A$ depends only on \eqref{eq:data}. On $\B$ the
walks generate $\Z^m$ and \eqref{eq:dense} holds uniformly.
\end{proposition}

That is, $\A$ is a union of fibres of the map $\mathcal D$ in \eqref{eq:data}.

\begin{proposition}\label{prop:encode}
For each fixed $k\ge1$ there exist a constant $c>0$ and a sequence
of integers $m=m(N)<N$ with $N-m=O_k(N/\sqrt{\log N})$
such that the following holds. For each sufficiently large $N$
let $\varnothing\ne\B\subseteq\A$ be families of isomorphism
types of graphs of order $m(N)$ with $k$ marks. Suppose that
membership in $\A$ depends only on \eqref{eq:data} and that
\eqref{eq:generate} and \eqref{eq:dense} hold uniformly on $\B$
as $N\to\infty$. Then, for all sufficiently large $N$,
\[
                  D_N\ge|\B|-e^{-cN\sqrt{\log N}}|\A|.
\]
\end{proposition}

We now deduce Theorem~\ref{thm:count}.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Take $k$ from Proposition~\ref{prop:core} and $m$ from
Proposition~\ref{prop:encode}. For the families in
Proposition~\ref{prop:core} at order $m$,
\[
       e^{-cN\sqrt{\log N}}\frac{|\A|}{|\B|}
            \le \exp\big(O(m)-cN\sqrt{\log N}\big)=o(1).
\]
Hence $D_N\ge(1-o(1))|\B|$, so
\[
 \log_2 D_N\ge\binom m2-O(m^{7/4})
        \ge\binom N2-O\big(N(N-m)+m^{7/4}\big).
\]
The choice of $m$ gives the required bound.
\end{proof}

\subsection{A determinant with one variable per mark}

In Proposition~\ref{prop:encode} we use one auxiliary graph for
many inputs. Let $(X,Y)$ and $(G,U)$ have $k$ marks each and
suppose the $U_i$ are pairwise disjoint. Write
\[
 (X,Y)\star(G,U)=
 \begin{pmatrix}X&YU^T\\ UY^T&G\end{pmatrix}.
\]
This joins every vertex in $Y_i$ to every vertex in $U_i$
for each $i$ and forgets the marks. Disjointness ensures
that the graph is simple. Schur complementation gives
\begin{equation}\label{eq:join}
 \frac{f_{(X,Y)\star(G,U)}(t)}{f_G(t)}
       =\det\big(tI-X-YR_{G,U}(t)Y^T\big).
\end{equation}
We will have $R_{G,U}=H+\diag(h_1,\ldots,h_k)$, where
$H\in\Q(t)^{k\times k}$ is symmetric, is $O(t^{-1})$ at
infinity and is entrywise nonnegative for large positive $t$.
For fixed $H$ and indeterminates $\mathbf s=(s_1,\ldots,s_k)$ put
\begin{equation}\label{eq:poly}
 P_{X,Y,H}(\mathbf s)=
   \det\big(tI-X-Y(H+\diag(s_1,\ldots,s_k))Y^T\big).
\end{equation}
The degree in each $s_i$ is at most one, since its coefficient
matrix $-Y_iY_i^T$ has rank at most one.

\begin{lemma}\label{lem:coeff}
For fixed $H$ as above, the terms of total degree at most two
in \eqref{eq:poly} determine $R_{X,Y}$.
\end{lemma}

\begin{proof}
Write $P=P_{X,Y,H}$ and
$D=Y^T(tI-X-YHY^T)^{-1}Y$. The constant coefficient $P(0)$
has leading term $t^m$ at infinity. The determinant lemma gives
\[
 \frac{P(\mathbf s)}{P(0)}=\det(I-\diag(\mathbf s)D).
\]
The coefficient of $s_i$ is $-D_{ii}$, and for $i\ne j$ that
of $s_is_j$ is $D_{ii}D_{jj}-D_{ij}^2$. The Neumann series for
the inverse defining $D$ has nonnegative entries for large positive
$t$, which specifies the square roots as rational functions.
The resolvent identity gives $D=R_{X,Y}+R_{X,Y}HD$, whence
$R_{X,Y}=D(I+HD)^{-1}$.
\end{proof}

\subsection{Two ways a fixed attachment can fail}

Two different marked graphs can give the same spectrum after
the same attachment is added. For a related formula for joining
rooted trees at their roots, see Schwenk
\cite[Theorem~2]{Schwenk}. Here we use a direct determinant
expansion valid for any graph with a leaf. Let $X_1$ and $X_2$
be the subgraphs induced by the nine lettered vertices in
Figure~\ref{fig:failure}, marked at $v_1=\mathrm{i}$ and
$v_2=\mathrm{g}$, respectively.
In alphabetical order both walk matrices
$[e_{v_i},X_i e_{v_i},\ldots,X_i^8 e_{v_i}]$ have determinant
$-1$. Both graphs have $\det(I\pm X_i)=-1$, and their marked
moments begin $1,0,1,0$. Expanding $tI-X$ along the row and
column of a leaf $v$ with neighbour $u$ gives
$f_X=t f_{X-v}-f_{X-\{u,v\}}$. Applying this recurrence gives
\[
 f_{X_1}-f_{X_2}=-t(t^2-1),\qquad
 f_{X_1-v_1}-f_{X_2-v_2}=-t^2(t^2-2).
\]
Joining $v_i$ by an edge to one end of a new three-vertex path
$P_3$ gives the characteristic polynomial
$(t^3-2t)f_{X_i}-(t^2-1)f_{X_i-v_i}$.
The two polynomials agree, although the resulting graphs have
maximum degrees four and three. Thus a fixed substitution may
lose information even when both walk matrices are unimodular.

\begin{figure}
\centering
\tikzset{
  letter/.style={circle,draw=ink,fill=white,line width=.55pt,
    minimum size=4.45mm,inner sep=0pt,font=\footnotesize\sffamily,text=ink},
  root/.style={letter,draw=rust,fill=rust!6,text=rust,
        double=white,double distance=.85pt,line width=.55pt}
}
\begin{tikzpicture}
\foreach \i/\shiftx in {1/0,2/7.63}{
  \begin{scope}
  \pgftransformxshift{\shiftx cm}
  \node[letter] (a) at (3.82,0) {a};
  \node[letter] (b) at (4.78,0) {b};
  \node[letter] (c) at (4.30,.84) {c};
  \node[letter] (d) at (3.04,0) {d};
  \draw[edge line] (a)--(b) (b)--(c) (c)--(a) (d)--(a);
  \ifnum\i=1
    \node[root] (v) at (1.50,0) {i};
    \node[letter] (g) at (2.27,0) {g};
    \node[letter] (e) at (3.82,-.81) {e};
    \node[letter] (f) at (5.56,0) {f};
    \node[letter] (h) at (6.34,0) {h};
    \draw[edge line] (v)--(g) (g)--(d) (a)--(e) (b)--(f) (f)--(h);
  \else
    \node[root] (v) at (2.27,0) {g};
    \node[letter] (h) at (3.04,-.81) {h};
    \node[letter] (f) at (5.19,.84) {f};
    \node[letter] (e) at (5.56,0) {e};
    \node[letter] (i) at (6.34,0) {i};
    \draw[edge line] (v)--(d) (d)--(h) (c)--(f) (b)--(e) (e)--(i);
  \fi
  \node[open point,draw=teal] (x) at ([xshift=-.64cm]v.center) {};
  \node[open point,draw=teal] (y) at ([xshift=-.52cm]x.center) {};
  \node[open point,draw=teal] (z) at ([xshift=-.52cm]y.center) {};
  \draw[new edge] (z)--(y) (y)--(x);
  \draw[bridge] (x)--(v);
  \node[label text,text=teal] at ([yshift=4.8mm]y.center) {$P_3$};
  \node[label text,text=rust] at ([yshift=-5.5mm]v.center) {$v_{\i}$};
  \node[text=ink] at (4.30,-1.47) {$X_{\i}$};
  \end{scope}
}
\end{tikzpicture}
\caption{The lettered vertices induce $X_1$ and $X_2$.
In each panel the dashed edge joins the doubly circled vertex
to an end of the new path $P_3$.
The extended graphs are cospectral, with maximum degrees four
on the left and three on the right.}
\label{fig:failure}
\end{figure}

There is a second difficulty. A spectrum may determine the
marked input uniquely among graphs made with a given attachment
and still admit a graph in which that attachment cannot occur.

Take $G$ to be the path $xyz$, with marks $\{x\},\{y\}$ in
that order. On the left of Figure~\ref{fig:leaf}, $X$ is the
triangle $uvw$ with a leaf $p$ at $w$, marked at $v$ and $p$.
The columns $e_v,e_p,Xe_p,Xe_v$ generate $\Z^4$. Direct
expansion shows that the two graphs in the figure have
the same characteristic polynomial, namely
\[
             t(t+1)(t^2+t-1)(t^3-2t^2-4t+7).
\]
The graph on the right has no leaf, whereas $z$ must remain
a leaf in any graph obtained by this attachment. The two cycles
on the right have lengths three and five and meet at a single
vertex. This cospectral pair is the case $e=1$ of Liu et al.\
\cite[Remark~2 following Theorem~4.8]{LHWL}. In their notation,
the graphs on the left and right are $H(1,0,1,1,1)$ and $B(2,4)$,
respectively. We next show that the spectrum also determines
the marked input among graphs admitting the specified attachment.

\begin{figure}
\centering
\tikzset{old vertex/.style={point,minimum size=5.7pt},
  path vertex/.style={open point,draw=teal,minimum size=6.3pt,line width=.85pt}}
\begin{tikzpicture}
\node[old vertex] (u) at (0,0) {};
\node[old vertex] (v) at (1.37,.79) {};
\node[old vertex] (w) at (1.37,-.79) {};
\node[path vertex] (x) at (2.87,1.23) {};
\node[old vertex] (p) at (2.87,-1.23) {};
\node[path vertex] (y) at (3.80,0) {};
\node[path vertex] (z) at (5.35,0) {};
\draw[edge line] (u)--(v) (v)--(w) (w)--(u) (w)--(p);
\draw[new edge] (x)--(y) (y)--(z);
\draw[bridge] (v)--(x) (p)--(y);
\node[label text,anchor=east] at (-.11,0) {$u$};
\node[label text,anchor=south] at (1.37,.91) {$v$};
\node[label text,anchor=north] at (1.37,-.91) {$w$};
\node[label text,anchor=north] at (2.87,-1.35) {$p$};
\node[label text,anchor=south,text=teal] at (2.87,1.35) {$x$};
\node[label text,anchor=south west,text=teal] at (3.80,.06) {$y$};
\node[label text,anchor=west,text=teal] at (5.46,0) {$z$};
\node[old vertex] (a) at (8.51,.79) {};
\node[old vertex] (b) at (8.51,-.79) {};
\node[old vertex] (c) at (9.88,0) {};
\node[old vertex] (d) at (10.81,1.23) {};
\node[old vertex] (e) at (12.31,.79) {};
\node[old vertex] (f) at (12.31,-.79) {};
\node[old vertex] (g) at (10.81,-1.23) {};
\draw[edge line] (a)--(b) (b)--(c) (c)--(a)
                 (c)--(d) (d)--(e) (e)--(f) (f)--(g) (g)--(c);
\node[label text] at (2.67,-2.06) {$H(1,0,1,1,1)$};
\node[label text] at (10.41,-2.06) {$B(2,4)$};
\end{tikzpicture}
\caption{The cospectral pair in \cite[Remark~2]{LHWL}.
The open vertices form the path $xyz$. The dashed edges $vx$
and $py$ record the ordered marks $\{v\},\{p\}$ of $X$.
Only the graph on the left admits this attachment.}
\label{fig:leaf}
\end{figure}

To see that the marked input is unique, let $A$ be a graph
with this spectrum and a leaf. Since $\tr A^2=16$ and
$\tr A^3=6$, it has eight edges and one triangle. Write $d_i$
for its degrees and $c_4$ for its number of four-cycles. Counting closed walks
of length four by the number of distinct vertices visited gives
\[
     64=2\sum_i d_i^2-16+8c_4,\qquad
     \sum_i(d_i-2)^2+4c_4=4.
\]
The deviations $d_i-2$ sum to two and include $-1$. The
remaining deviations sum to three, so their squares sum to at
least three. Equality forces three entries equal to one and
all others zero. Thus the degrees are $1,2,2,2,3,3,3$ and
$c_4=0$. There are no isolated vertices and only one leaf, so
every component contains a cycle. Since there is just one
triangle and no four-cycle, two components would require at
least $3+5$ vertices. Hence the graph is connected.

Remove the leaf and continue removing leaves until none remain.
Each deletion preserves the excess of edges over vertices.
The remaining graph has at most six vertices and all its degrees
are two or three. Exactly two vertices have degree three, since
the degrees sum to twice the number of edges. Following the
paths between these two vertices gives either two disjoint
cycles joined by a path or three internally disjoint paths
with common endpoints. The former again needs at least eight
vertices. In the latter, two paths have lengths one and two
to make the triangle. The third has length at least four to
avoid a second triangle and a four-cycle. Thus it has length
four, and only the original leaf was removed.

The neighbour of the leaf has degree two in this six-vertex
graph. Unless it is the middle vertex of the four-edge path,
deleting the leaf and its neighbour leaves either a five-cycle
or a triangle with a pendant path of length two. Their adjacency
determinants are $2$ and $-2$, respectively. But $f_A(0)=0$,
so the leaf recurrence forces the remaining determinant to be
zero. We thus obtain the graph on the left. Its only leaf fixes
$z$ and hence $y$. The reflection interchanging $v,w$ and $x,p$
interchanges the two possible choices of $x$. The marked input
is therefore unique up to isomorphism.

Section~\ref{sec:sep} addresses the first difficulty by varying
the rational substitution. Sections~\ref{sec:read}--\ref{sec:assembly}
address the second by making the attachment recoverable.

\section{Graphs with two prescribed determinant conditions}\label{sec:units}

Let $U_n$ be the number of labelled graphs $W$ on $[n]$ for
which both $\det(I+W)$ and $\det(I-W)$ have absolute value one.
The condition at $-1$ will be used to recognize the cliques.
Keeping both signs will allow us to add paths without creating
large eigenspaces at either exceptional value.

\begin{lemma}\label{lem:units}
For all sufficiently large $n$,
\[
                     U_n\ge 2^{\binom n2-O(n\log^3 n)} .
\]
\end{lemma}

We first control ranks over all fields at once. For a square integer
matrix $W$, let $\nu(W)$ be the maximum of
$\dim\ker(\lambda I-W)$ as the field runs through $\C$ and all
$\overline{\F}_p$, and $\lambda$ runs through that field. In
positive characteristic $p$, we reduce the entries of $W$ modulo $p$.

\subsection{Exceptional primes and binary patterns}

We use two elementary facts about polynomials in $\Z[t]$.
In both lemmas the degrees and coefficient bit lengths are
bounded by a polynomial in $n$. The constants in the conclusions
depend only on the corresponding input bounds.

\begin{lemma}\label{lem:primes}
Suppose a finite nonempty family of such polynomials has no
common complex root. There are at most $n^{O(1)}$ primes $p$
for which the reductions have a common root in $\overline{\F}_p$.
\end{lemma}

\begin{proof}
Let $D$ be the maximum degree. The products of the given
polynomials by $1,t,\ldots,t^D$ span $1$ over $\Q$. Indeed,
in a B\'ezout identity reduce all but one multiplier modulo a
polynomial of degree $D$ in the family, then determine its own
multiplier by division. The constant case is immediate.
Select a basis from these products and take a nonzero maximal
minor of its coefficient matrix. By Cramer's rule the identity
persists away from the prime divisors of that minor. Hadamard's
inequality bounds its bit length by $n^{O(1)}$.
\end{proof}

\begin{lemma}\label{lem:patterns}
Let $F_1/D,\ldots,F_a/D$ be a list of rational functions with
$a=n^{O(1)}$ and with numerators and common denominator as above.
Across all the fields used in defining $\nu$, the list assumes
at most $n^{O(1)}$ distinct values in $\{0,1\}^a$ at points where
$D\ne0$.
\end{lemma}

\begin{proof}
For $\epsilon\in\{0,1\}^a$ put
\[
 L_\epsilon=\prod_{\epsilon_i=1}F_i
                \prod_{\epsilon_i=0}(D-F_i).
\]
At a point realizing $\epsilon$, only $L_\epsilon$ is nonzero
among these products. Thus in any one characteristic the products
corresponding to realized patterns are linearly independent.
Choose a basis of the rational span from the whole list of
products. As in Lemma~\ref{lem:primes}, a nonzero basis minor
leaves only polynomially many exceptional primes. In every other
characteristic a realized pattern must index a basis element.
Indeed, the basis expansions remain valid by Cramer's rule.
If a realized pattern were omitted, all basis products would
vanish at its realizing point, whereas its own product would not.
There are polynomially many basis elements, and at each exceptional
prime the same degree bound limits the number of independent
products.
\end{proof}

For a uniformly random labelled graph $W$ of order $n$ and each
integer $1\le l\le n$, we claim that
\begin{equation}\label{eq:null}
 \Pr\{\nu(W)\ge l\}
 \le n^{O(1)}\sum_{j=l}^n\binom nj 2^{-\binom j2}.
\end{equation}
At nullity $j$, a symmetric matrix has a nonsingular principal
submatrix of order $n-j$. To see this in any characteristic, take
coordinate vectors whose images form a basis modulo the radical
of the associated bilinear form. For a fixed choice of omitted
indices expose all edges except those within the omitted set.
The Schur complement of the principal submatrix in $tI-W$ must
vanish at $t=\lambda$. Thus the $\binom j2$ unexposed edge
indicators are values of rational functions of one parameter,
with the principal determinant as denominator. Cofactor expansion
gives the polynomial bounds of Lemma~\ref{lem:patterns}, independently
of the exposed edges. The empty principal block has determinant
one. Summation proves \eqref{eq:null}. In particular,
$\nu(W)=O(\log n)$ with probability tending to one.

\subsection{A symmetric integral extension}

We use the classical pairing on the cokernel of a nonsingular
symmetric integral matrix. See Wall \cite[Section~7, p.~296]{Wall}
for this construction. In the extension below we also need
simultaneous bounds on the number and size of the new entries,
as well as prescribed parities.

\begin{lemma}\label{lem:completion}
Suppose $A$ is symmetric and integral, of order at most $n$, with
entries of absolute value at most one and odd determinant. Suppose
also that $\dim\ker(A\bmod p)=O(\log n)$ for every prime $p$.
Then $A$ is a principal submatrix of a symmetric integral matrix
of determinant $\pm1$ obtained by adjoining $O(\log n)$ indices.
The new entries have $O(\log^2 n)$ bits and are odd on the
diagonal and even off it.
\end{lemma}

\begin{proof}
Write $A$ also for the current matrix and $n_A$ for its order.
While the maximum modular nullity exceeds one, adjoin a column
$x$, its transpose and a diagonal entry one. For each prime
dividing the current determinant prescribe a residue for $x$
which is not orthogonal to the kernel at that prime. These
conditions and evenness of $x$ are compatible by the Chinese
remainder theorem. Adding a vector from $2A\Z^{n_A}$ preserves evenness
and the required nonorthogonality at every such prime,
so we may take $\norm{A^{-1}x}_\infty\le1$.

The determinant stays odd. At a prime dividing the old determinant
the last coordinate of a new kernel vector vanishes, by testing
the old equations on the old kernel. The last equation cuts that
kernel by one dimension. Elsewhere the new nullity is at most
one. Thus $O(\log n)$ steps suffice. At each step the largest
absolute entry grows by at most a factor equal to the current
order, by the bound on $A^{-1}x$. After $O(\log n)$ steps
the entries still have $O(\log^2 n)$ bits.

Put $d=|\det A|$. If $d=1$ we are done. Otherwise the Smith
normal form shows that the cokernel $\Z^{n_A}/A\Z^{n_A}$ is
cyclic of order $d$, since at most one invariant factor is
divisible by any given prime. Write $[x]$ for the class of $x$.
The pairing with values in $\Q/\Z$
\[
   ([x],[y])\longmapsto x^TA^{-1}y\bmod\Z
\]
is well defined and nondegenerate, since an element pairing
trivially with every coordinate vector belongs to $A\Z^{n_A}$.
For a representative $v$ of a generator write the self-pairing
as $a/d\bmod\Z$. Nondegeneracy gives $\gcd(a,d)=1$.

We construct a symmetric integral matrix $U$ of order two and
a column $z$ modulo $d$ with
\begin{equation}\label{eq:binaryform}
 |\det U|=d,\qquad U\equiv-azz^T\pmod d,\qquad
 U\equiv I\pmod 2,\qquad \max|U_{ij}|=O(d).
\end{equation}
Dirichlet's theorem on primes in arithmetic progressions gives
a prime $P\equiv-a\pmod d$ with $P\equiv3\pmod4$, since $d$ is
odd. As $-1$ is a nonsquare modulo $P$, we can choose
$\epsilon\in\{1,-1\}$ and $b$ with
$b^2\equiv-\epsilon d\pmod P$. Start with
\[
 U=\begin{pmatrix}P&b\\b&(b^2+\epsilon d)/P\end{pmatrix},
 \qquad z=(1,bP^{-1})^T\bmod d .
\]
This gives the first two properties in \eqref{eq:binaryform}.
A congruence $U\mapsto S^TUS$ with $S$ unimodular preserves them
if $z$ is changed to $S^Tz$. No size bound for $P$ is needed.

Indeed, write the entries of the current form as $u,v',w$, with
$v'$ off the diagonal. If $u\ne0$, shear to make $2|v'|\le|u|$.
If $|w|<|u|$, interchange the two coordinates and repeat. Each
interchange decreases $|u|$. When $|w|\ge|u|>0$ we have
$d\ge |uw|-|v'|^2\ge3|uw|/4$, so all entries are $O(d)$. If $u=0$, then $|v'|=\sqrt d$
and a shear reduces $w$ modulo $2|v'|$. Finally the reduction
of the form modulo two is nonsingular and nonalternating, since
the original first diagonal entry was odd. Place an odd diagonal
entry first and, if necessary, add the first basis vector to the
second. This gives the two remaining properties.

Represent $z_1[v]$ and $z_2[v]$ by even columns of a matrix $Z$.
This is possible because multiplication by two is invertible on
the cokernel. Reduce each column modulo $2A\Z^{n_A}$ as before.
The extension
\[
                \begin{pmatrix}
                A&Z\\ Z^T&Z^TA^{-1}Z+U/d
                \end{pmatrix}
\]
is integral by \eqref{eq:binaryform} and the pairing. Its lower
right block reduces to $I$ modulo two, since $d$ is odd and $Z$
is even. Its determinant is $\det(A)\det(U/d)=\pm1$. The bounds
on $A^{-1}Z$ and $U/d$ show that the last two indices cost only
$O(\log n)$ further bits.
\end{proof}

\subsection{Realizing both signs in one graph}

We now prove Lemma~\ref{lem:units}. Start with a typical graph on
$n-\lceil C\log^3 n\rceil$ prescribed vertices, where $C$ is a
sufficiently large constant. By \eqref{eq:null} we can restrict to
graphs $W$ with $\nu(W)=O(\log n)$. At vertices whose coordinate
functionals form a basis of the dual of $\ker(I+W)$ over $\F_2$,
attach one leaf each. If $E$ consists of the corresponding
coordinate columns, the enlarged kernel equations modulo two are
\[
          (I+W)u+Ev=0,\qquad E^Tu+v=0 .
\]
Testing the first equation on the old kernel gives $v=0$, and
then $u=0$. For the new graph $W_0$ both $I\pm W_0$ have odd
determinant. At every prime each nullity has increased by at
most the number of new vertices.

Apply Lemma~\ref{lem:completion} to $I+W_0$ and $I-W_0$ separately.
Append one-dimensional summands $[1]$ or $[-1]$ to equalize the
numbers of new diagonal entries in each odd residue class modulo
four, and order the new indices accordingly. Denote their common
index set by $J$ and let $I_J$ be the identity on those
coordinates. For $\sigma=\pm1$ we can now write the two
extensions as
\begin{equation}\label{eq:both}
 (I+\sigma W_0)\oplus(-I_J)+
 \sum_{j\in J}\big[e_j(c_j-\sigma d_j)^T+
                    (c_j-\sigma d_j)e_j^T\big]
\end{equation}
with integral columns $c_j,d_j$ of $O(\log^2 n)$-bit entries.
Indeed, assign each off-diagonal correction to one of its new
endpoints, using the same endpoint for both signs. Assign half
of each diagonal correction to its own index. The corresponding
entries for the two signs have the same parity, so their
half-sums and half-differences are integral.

We now realize these columns using binary matrices. For a related
use of powers of two in determinant expansions, see Shitov
\cite[Lemma~7]{Shitov}. Choose $b=O(\log^2 n)$ so that every
entry to be represented has absolute value less than $2^b$.
We construct a binary lower unitriangular matrix $T$ of order
$4b$ for which $T^{-1}e_1$ contains two copies each of $2^i$
and $-2^i$ for $0\le i<b$. Starting from the first coordinate
$1$, take its negative twice and then negate the third coordinate.
This gives $1,-1,-1,1$. Each subsequent signed power is the
negative sum of two earlier equal entries. These are triangular
equations with binary coefficients. Each required column is
therefore $DT^{-1}e_1$ for a binary matrix $D$, with each row
chosen by the signed binary expansion of one integer.

Retain $W_0$ and the initially isolated indices $J$. For each
$j\in J$ take two separate bipartite graphs with biadjacency
matrix $T$, one for $d_j$ and one for $c_j$. Thus $T$ records
edges from the first part (rows) to the second (columns).
Use the respective matrix $D$ for each copy. Attach a leaf to
every vertex of both graphs. Join the second part to the retained
vertices by $D$. In the graph for $d_j$ join $j$ to the first
vertex of the first part. In the graph for $c_j$ join $j$ to
the leaf at that vertex instead. Give $j$ one more private leaf.

Figure~\ref{fig:signs} illustrates the two ways of joining $j$.
In this example $b=1$, the parts of each copy are indexed by
$x_1,\ldots,x_4$ and $y_1,\ldots,y_4$, and
\[
       T=\begin{pmatrix}
          1&0&0&0\\1&1&0&0\\1&0&1&0\\0&0&1&1
         \end{pmatrix},
       \qquad T^{-1}e_1=(1,-1,-1,1)^T .
\]
Taking $D=e_re_1^T$ for a retained vertex $r\ne j$ gives
$c_j=d_j=e_r$. Only the edge at $j$ distinguishes the two
contributions.

\begin{figure}
\centering
\tikzset{
  part vertex/.style={circle,draw=ink,fill=white,inner sep=.4pt,
    minimum size=5.6mm,font=\footnotesize,text=ink},
  kept/.style={part vertex,draw=rust,fill=rust!6,text=rust,line width=.8pt},
  leaf/.style={open point,draw=ink,minimum size=4.7pt}
}
\begin{tikzpicture}
\node[kept] (j) at (0,2.18) {$j$};
\node[leaf] (leafj) at (0,2.81) {};
\node[kept] (r) at (0,-2.18) {$r$};
\draw[edge line] (j)--(leafj);
\foreach \side in {-1,1}{
  \foreach \i/\a in {2/.98,1/2.46,3/3.94,4/5.42}{
    \node[part vertex] (x\i) at (\side*\a,.62) {$x_{\i}$};
    \node[part vertex] (y\i) at (\side*\a,-.62) {$y_{\i}$};
    \node[leaf] (l\i) at (\side*\a,1.20) {};
    \node[leaf] (m\i) at (\side*\a,-1.20) {};
    \draw[edge line] (l\i)--(x\i) (y\i)--(m\i);
  }
  \foreach \a/\b in {1/1,2/1,2/2,3/1,3/3,4/3,4/4}
    \draw[edge line] (x\a)--(y\b);
  \draw[new edge] (r)--(y1);
  \ifnum\side<0
    \draw[bridge] (j)--(x1);
  \else
    \draw[bridge] (j)--(l1);
  \fi
}
\node[label text] at (-4.4,2.05) {Column $d_j$};
\node[label text] at (4.4,2.05) {Column $c_j$};
\node[label text] at (-4.4,-1.98) {$(j,r):\ -\sigma$};
\node[label text] at (4.4,-1.98) {$(j,r):\ +1$};
\end{tikzpicture}
\caption{The two copies used for one index $j$ when
$c_j=d_j=e_r$. The dashed edge goes to $x_1$ on the left
and to the new vertex at $x_1$ on the right. The small circles mark the vertices eliminated first,
including the degree-two vertex next to $x_1$ on the right.
The lower labels give the contributions to entry $(j,r)$
after both eliminations.}
\label{fig:signs}
\end{figure}

Write $A_{\mathrm{new}}$ for the resulting adjacency matrix. In $I+\sigma A_{\mathrm{new}}$ first eliminate all vertices
introduced as leaves outside $W_0$, including those that
acquired a second neighbour.
Their principal block is the identity. Two of them meet $j$,
so the new diagonal entry at $j$ is $1-2=-1$. In the copy for
$c_j$ the two edges through the eliminated vertex give the
entry $-\sigma^2=-1$ between $j$ and the first vertex of the
first part. Thus the bipartite block and its coupling from
the retained vertices are
\[
 \sigma\begin{pmatrix}0&T\\T^T&0\end{pmatrix},\qquad
 \begin{pmatrix}\beta e_je_1^T&\sigma D\end{pmatrix},
 \qquad
 \beta=\begin{cases}\sigma&\text{for }d_j,\\-1&\text{for }c_j.\end{cases}
\]
Eliminating this block adds
$-\beta(e_jv^T+ve_j^T)$ with $v=DT^{-1}e_1$. In the example
the two contributions to the $(j,r)$ entry add up to $1-\sigma$.
Each eliminated block has determinant of absolute value one.
The remaining matrix is exactly \eqref{eq:both}.

This uses $O(\log^3 n)$ new vertices including the first leaves.
Pad to order $n$ with isolated vertices. The original graph is
still induced on its prescribed labels, so distinct initial
graphs give distinct labelled outputs. This proves
Lemma~\ref{lem:units}.\hfill$\square$

\section{Generating the integer lattice by walks}
\label{sec:walks}

We prove Proposition~\ref{prop:core}. Put
$r=\lceil m^{3/4}\rceil$ and $n=m-3r$. Require that
$|f_X(1)|=|f_X(-1)|=1$ and that the first three marks $a,b,c$
be disjoint sets of size $r$ satisfying
\begin{equation}\label{eq:abc}
                       Xa=b,\qquad Xb=a+c .
\end{equation}
These conditions define $\A$, with the remaining marks unrestricted.
They can be read from \eqref{eq:data}, since it gives the Gram
matrix of $[Y,XY]$ and thus the squared norms of the differences
in \eqref{eq:abc}.

The edges between $a$ and $b$ form a matching covering both sets.
Each vertex of $c$ has a unique neighbour in $b$. Each vertex of
$b$ must see at least one vertex of $c$, since otherwise it belongs
to an isolated edge, contrary to the determinant conditions.
Thus there is a second perfect matching. In the order given by
the other vertices, $c,b,a$, the matrix has the form
\begin{equation}\label{eq:core}
 X=\begin{pmatrix}
 W&V&0&0\\ V^T&B&I&0\\0&I&0&I\\0&0&I&0
 \end{pmatrix}.
\end{equation}
Let $A_{P_3}$ be the adjacency matrix of a three-vertex path
in path order. At $t=\pm1$ the matrix $tI-A_{P_3}$ has determinant
$-t$ and the first diagonal entry of its inverse is zero. Start with
$r$ separate path blocks and the block $tI-W$. The terms from
$B$ and $V$ couple the first vertices of the paths to one
another and to $W$. To eliminate these terms, add $t$ times
the last row of each path to its middle row. The resulting
middle row has just one nonzero entry, $-1$, in the first
column of that path. Expanding first along these rows,
then along the last columns and finally along the middle
columns of the paths gives
$f_X(t)=(-t)^r f_W(t)$ at both signs, independently of $V$ and
$B$. This leaves all entries of $V$ and all edges of $B$ free.

\subsection{Adding random rows and columns}

By \eqref{eq:null} and Lemma~\ref{lem:units}, all but $o(U_n)$ of
the labelled choices of $W$ counted by $U_n$ satisfy
$\nu(W)\le n^{3/5}$. Indeed the unconditioned probability of
exceeding this bound is $\exp(-\Omega(n^{6/5}))$. Fix any such
$W$. Choose the entries of $V$ and the upper triangular entries
above the diagonal of the adjacency matrix $B$ independently,
each zero or one with equal probability. We call such entries
fair bits.

\begin{lemma}\label{lem:small}
There is an absolute $h$ such that $\Pr\{\nu(X)\le h\}\ge 0.98$
for all sufficiently large $n$, uniformly in the fixed $W$.
\end{lemma}

We use a bordering argument inspired by the rank analysis of
Costello, Tao and Vu \cite[Section~2]{CTV}. Here the original
block is fixed and the bound must hold simultaneously for every
eigenvalue in every characteristic.

Let $X_l$ retain $W$ and the first $l$ vertices of $c$ together
with their paths. Write $V_l,B_l$ for the corresponding submatrices.
The values $\lambda=\pm1$ are excluded over every field. At other
values, eliminating the two pendant vertices of each path
identifies the eigenspace with the kernel of
\begin{equation}\label{eq:L}
 L_l(\lambda)=
 \begin{pmatrix}
 \lambda I-W&-V_l\\
 -V_l^T&(\lambda-\lambda/(\lambda^2-1))I-B_l
 \end{pmatrix}.
\end{equation}
For a vector $(u,z)$ in this kernel the deleted coordinates are
$\lambda z/(\lambda^2-1)$ and $z/(\lambda^2-1)$. Each step adds
one row and its transpose, with fresh off-diagonal entries up
to sign.

A parameter consists of a characteristic and a scalar
$\lambda\ne\pm1$ in the corresponding field used to define $\nu$.
Write $j_l(\lambda)=\dim\ker L_l(\lambda)$, suppressing the
characteristic. In characteristic zero put $K=\C$. In positive
characteristic $p$ use $K=\F_p(\lambda)$, with
$d=[K:\F_p]$ and $q=|K|=p^d$. Kernel dimensions do not change under extension of the
field. Put $Q=\min(q,n^{1/8})$ in this case, and $Q=n^{1/8}$
over $\C$. A \emph{fair column} has independent fair bits as
entries. A fair column of length $a$ belongs to
a fixed affine subspace of codimension $j$ with probability at
most $2^{-j}$. Indeed, after the free coordinates are exposed,
each pivot coordinate has at most one allowable value.

\subsection{A uniform concentration estimate}

With probability $1-o(1)$, for every $r/30\le l\le r$, every
parameter and every nonzero $v=(u,z)\in\ker L_l(\lambda)$ over
the field just specified, an independent fair column $\xi$ of length $n+l$ satisfies
\begin{equation}\label{eq:atom}
                 \sup_{x\in K}\Pr_\xi\{\xi^Tv=x\}\le C/Q
\end{equation}
with an absolute $C$. We prove the estimate in three steps.

\subhead{Small supports}
With high probability all these vectors have support of size at
least $\sqrt n$. Fix a smaller support of size $a$. Restrict
\eqref{eq:L} to those columns and to the rows belonging to
vertices of $c$ outside the support. This is, up to sign, a
rectangle of independent fair bits. Symmetry causes no repetition
because the row and column indices are disjoint. A first half of
the rows gives full column rank over $\Q$ except with probability
$e^{-\Omega(l)}$, by exposing the columns and applying the pivot
bound. One nonzero maximal minor has $O(a\log(2a))$ bits. For
each prime dividing it, the independent second half gives the
same bound on the probability of rank failure. These estimates
sum to $o(1)$ over $l$ and the $\exp(O(\sqrt n\log n))$ possible
supports. The rectangles do not depend on $\lambda$.

\subhead{Large characteristic or large extension degree}
A sum of $a$ nonzero multiples of independent fair bits has largest atom
$O(a^{-1/2}+1/p)$, with $1/p=0$ in characteristic zero.
In a finite field, Fourier inversion and H\"older's inequality
bound each atom by
\[
              \frac1p\sum_{j=0}^{p-1}|\cos(\pi j/p)|^a .
\]
In fact each nonzero coefficient gives a uniform evaluation
over $\F_p$ as the additive character varies. In characteristic
zero the group generated additively by the coefficients is free
abelian of finite rank. Outside this group the probability is
zero. Each nonzero coefficient induces a surjective character
on its dual torus, so integration against Haar probability gives
the corresponding integral on $[0,1]$. The bound follows from
$|\cos(\pi x)|\le \exp(-c\,\mathrm{dist}(x,\Z)^2)$. Here
$\mathrm{dist}(x,\Z)=\min_{a\in\Z}|x-a|$. This proves
\eqref{eq:atom} over $\C$ and for $p>n^{1/8}$.

If $d>\log_2 n$, the $\F_p$-span of the coordinates of the
full eigenvector is nonzero and stable under multiplication by
$\lambda$, hence is $K$. The two deleted groups of coordinates
are scalar multiples of $z$. Thus the remaining coordinates
span a space of dimension at least $d/3$. Conditioning on all
bits except those at independent coordinates gives an atom bound
$2^{-d/3}$.

\subhead{Small characteristic and small extension degree}
Suppose $p\le n^{1/8}$ and $d\le\log_2 n$, so
$\log q=O(\log^2 n)$. We may first exclude $z=0$. For fixed
$\lambda$ there are at most $q^{n^{3/5}}$ candidates in
$\ker(\lambda I-W)$, and for any nonzero one the probability
of $V_l^Tu=0$ is at most $2^{-l}$. This bound suffices even
after summing over the at most $\exp(O(\log^2 n))$ choices of
$p,d,\lambda,l$.

We claim that, with high probability, for every nonzero
$\F_p$-linear functional $\ell:K\to\F_p$ the column $\ell(u)$
has support at least $\sqrt n$. If $\phi$ is the minimal
polynomial of $\lambda$, put $g(T)=\phi(T)/(T-\lambda)$.
Apply $\ell$ to vectors coordinatewise and to polynomials
coefficientwise. Multiplying the first block equation by $g(W)$
and applying $\ell$ gives
\begin{equation}\label{eq:field}
             -\phi(W)\ell(u)=\sum_{j=1}^l \ell(z_jg)(W)v^{(j)} ,
\end{equation}
where $v^{(j)}$ denotes column $j$ of $V$. The coefficients
of $g$ in descending order form a triangular basis in
$1,\lambda,\ldots,\lambda^{d-1}$ with diagonal entries one.
For an index $j$ with $z_j\ne0$, the polynomial $\ell(z_jg)$
is therefore nonzero. Its value at $W$ has rank at least
$n-(d-1)n^{3/5}$, by factoring the polynomial over the algebraic
closure and using subadditivity of nullity for products.

For fixed parameters, $z,\ell$ and sparse $\ell(u)$, expose
all columns except this $v^{(j)}$. Equation~\eqref{eq:field}
has probability at most $2^{-n+o(n)}$ by the pivot bound.
There are at most $q$ functionals and $q^r$ choices of $z$,
and the number of sparse columns is at most
$\exp(O(\sqrt n\log n))$. In total there are $\exp(o(n))$
choices. This proves the claim. Every nontrivial additive
character now has Fourier coefficient of modulus at most
$\exp(-c\sqrt n/p^2)$ in the distribution of $\xi^Tv$.
Fourier inversion bounds its largest atom by
$q^{-1}+\exp(-c\sqrt n/p^2)$, completing \eqref{eq:atom}.

\subsection{Controlling all eigenspaces at once}

Here is the rest of the proof of Lemma~\ref{lem:small}. If the
current nullity $j$ is positive, the new nullity is $j-1$ unless
the off-diagonal part of the new column is orthogonal to
the old kernel. This follows by
testing the bordered system on the old kernel, just as in
Lemma~\ref{lem:completion}. In all cases the nullity increases
by at most one. We call the entries exposed through step $l$
the prefix at step $l$. For $w=4Q^{1/4}$ and $j\ge J_0$, with $J_0$
a sufficiently large absolute constant, the exceptional
probability on a prefix satisfying \eqref{eq:atom} is at most
\[
                     \min(2^{-j},C/Q)\le w^{-2}.
\]
Here $C/Q$ suffices above a fixed value of $Q$, and $2^{-j}$
suffices below it.

Consider a group of parameters with common $Q$, and fix
$J\ge J_0$. Suppose at most $M$ parameters have nullity
$j_l(\lambda)\ge J$ at each step under consideration. Starting
at $l_0$, track
\[
              Z_l=\sum_{j_l(\lambda)\ge J}w^{j_l(\lambda)-J}.
\]
Set the sum to zero permanently upon the first failure of the
bound $M$ or of \eqref{eq:atom} at the current prefix. This
stopping rule uses only exposed entries. A new term can enter
only with weight one. Each old weight contributes in conditional
expectation at most $w^{-1}+w w^{-2}=2/w$ times its former
value. If $\mathcal F_l$ denotes the information exposed by step
$l$, we obtain
\[
 \E(Z_{l+1}\mid\mathcal F_l)\le M+w^{-1/2} Z_l .
\]
Since $\nu(X_{l_0})\le n^{3/5}+l_0$, iteration for at least
$2(n^{3/5}+l_0)$ steps gives $\E Z_l\le3M$.
For every integer $L\ge0$, Markov's inequality bounds the
probability that the process has not stopped by that step and
some nullity is at least $J+L$ by $3Mw^{-L}$.

Apply this estimate first with $J=J_0$ and
$l_0=\lceil r/30\rceil$. For each $q<n^{1/8}$ there are at most $q$ parameters
at every prefix, since $q$ determines $p,d$ and the eigenvalues
in question lie in $\F_q$. Use $M=q$ and evaluate the bound
at the final step $r$. The sum of the bounds is at most
$\sum_{q\ge2}3q(4q^{1/4})^{-L}$, less than $0.01$ if $L$ is a
sufficiently large constant. Over $\C$ take $M=m$ and sum also
over every final step $l\ge\lceil r/5\rceil$. Since now
$w=4n^{1/32}$, increasing $L$ gives a constant bound $H$
on the complex nullities at all these steps with probability
$1-o(1)$.

Whenever this last bound holds at a prefix, the minors of order
$n+3l-H$ of $tI-X_l$ have no common complex root. Their degrees
and bit lengths are polynomial in $n$. By Lemma~\ref{lem:primes},
only polynomially many primes can have a nullity exceeding $H$,
and each contributes at most $m$ eigenvalues. Thus for all
$q\ge n^{1/8}$ together we can use $J=H+1$, $M=n^{O(1)}$ and
$l_0=\lceil r/5\rceil$. Here $Z_l$ sums over all parameters with $q\ge n^{1/8}$; at any
step $l\ge l_0$, if more than $M$ of them satisfy $j_l(\lambda)>H$,
then the preceding complex nullity bound fails at that step. Another constant choice of $L$
makes the final error $o(1)$. The probability of any stop due
to \eqref{eq:atom} is $o(1)$ by the simultaneous estimate.
This proves Lemma~\ref{lem:small}.\hfill$\square$

\subsection{From fields to the integer lattice}

By the Smith normal form, \eqref{eq:generate} holds precisely
when the walk columns span modulo every prime. Over a field, the
walk columns fail to span if and only if some nonzero eigenvector
over its algebraic closure is orthogonal to all the marks. Indeed
the orthogonal complement of the walk span for the standard
bilinear form is invariant under $X$. A nonzero invariant space
contains an eigenvector after extension of the field, and the
converse follows by taking powers. For fixed $\lambda$ the test
can be performed over $K$ itself by solving linear equations.

Fix a realization with $\nu(X)\le h$ for which
\eqref{eq:atom} holds. Add $a_0$ independent marks with fair bits
on the first $n+r$ vertices, zero elsewhere. Until their
restrictions span the dual of a given eigenspace, test the next
mark on one nonzero vector annihilated by the preceding marks.
Its restriction to the first $n+r$ coordinates is nonzero by
\eqref{eq:L}. The probability of no increase in rank is at
most $\min(1/2,C/Q)$. Thus the probability of failure for the
eigenspace is bounded by
\begin{equation}\label{eq:rank}
           \sum_{i=0}^{h-1}\binom{a_0}i
                     \min(1/2,C/Q)^{a_0-i}.
\end{equation}
For $q<n^{1/8}$ sum this bound with multiplicity at most $q$.
The sum is less than $0.01$ for $a_0$ sufficiently large. For
example, split at a fixed $q_0>2C$ and use the convergent
power sum above $q_0$. For the at most $m$ complex eigenvalues
the total is $o(1)$ on increasing $a_0$.

Once the walk columns span over $\Q$, select a nonzero full
minor of the walk matrix using powers below $m$. Its bit length
is $O(m^2\log m)$, so only polynomially many primes can still
fail. Condition on the first marks and use a fresh batch of
$a_0$ marks at the remaining prime--eigenvalue pairs with
$q\ge n^{1/8}$. Formula~\eqref{eq:rank} again gives total
failure probability $o(1)$, with $a_0$ a large enough fixed
constant. Thus a positive fraction of the choices admit marks
satisfying \eqref{eq:generate}. Set $k=3+2a_0$.

\subsection{Counting marked isomorphism types}

Before conditioning on the two determinants, the leading
$(n+r)$-vertex graph in \eqref{eq:core} is uniform. Its
adjacency matrix differs from $\one\one^T/2$ in norm by at most
$n^{3/5}$ except with probability $\exp(-\Omega(n^{6/5}))$.
Indeed, for each fixed unit vector the sum of the squared
coefficients of the independent bits in the quadratic form is
at most two. Apply Hoeffding's inequality
\cite[Theorem~2]{Hoeffding} to the centred form on a $1/4$-net
of the unit sphere. A maximal $1/4$-separated subset is such a
net and has size at most $9^{n+r}$ by packing balls of radius
$1/8$ inside the ball of radius $9/8$. Approximating a unit
eigenvector by a net point shows that the norm is at most twice
the largest absolute quadratic form on the net. The deterministic
diagonal shift has norm $1/2$. Lemma~\ref{lem:units} shows that the exceptional
probability is still $o(1)$ after conditioning. The two
matchings change the norm by at most two. The rank-one
approximation gives the eigenvalue bounds in \eqref{eq:dense},
and its quadratic form on $\one$ gives the edge estimate since
$r=o(m)$.

For the upper bound on $|\A|$ one needs to retain the factorial
in passing to unlabelled graphs. We adapt the usual orbit
count \cite[Section~2.3]{GR} to the two determinant conditions.
A permutation of $[n]$ moving
$j$ vertices fixes at most $\binom{n-j}2+j/2$ unordered pairs.
At least $j(n-2)/2$ pairs move, costing at least $j(n-2)/4$
independent bits in an invariant graph. There are at most
$n^j$ such permutations. In Burnside's formula the sum of
the fixed graph counts for $j>C\log^3 n$ is $o(U_n)$ by
Lemma~\ref{lem:units} if $C$ is large enough. The smaller
permutations contribute at most $\exp(O(\log^4 n))U_n$.
It follows that there are at most
$\exp(O(\log^4 n))U_n/n!$ choices of $W$ up to isomorphism.

Take one representative of each such $W$ for the upper bound,
order the $r$ paths, and allow all remaining marks. For the
lower bound fix the labels of the four vertex sets and the
two matchings in \eqref{eq:core}. Keep the choices of $W,V,B$
that satisfy the spectral bounds just proved and admit a list
of additional marks giving \eqref{eq:generate}. For each such
choice retain one successful list. Let $\B$ be the set of
resulting marked isomorphism types. At most
$m!$ labelled graphs represent one marked type. The two
bounds are
\[
 |\A|\le e^{O(m)}\frac{U_n 2^{nr+\binom r2}}{n!},
 \qquad
 |\B|\gg\frac{U_n 2^{nr+\binom r2}}{m!}.
\]
Since $\log(m!/n!)=O(r\log m)=o(m)$ and
$\binom m2-\binom n2=O(m^{7/4})$, these imply
Proposition~\ref{prop:core}.\hfill$\square$

\section{Separating polynomials by a rational substitution}
\label{sec:sep}

We turn to Proposition~\ref{prop:encode}. The following estimate
bounds the number of identifications made by substituting for one
of the variables in \eqref{eq:poly}. A bound for each fixed pair
followed by a union bound would be too weak, since the family
may have size exponential in $N^2$.

Write
\begin{equation}\label{eq:R}
                 R=\left\lceil C_0N/\sqrt{\log N}\right\rceil .
\end{equation}
Here $C_0>0$ is a constant to be chosen sufficiently large,
and $C_1>0$ below is fixed. The constants implicit in the degree and bit bounds below are
fixed. Lists have a common length polynomial in $N$. Polynomial
coefficients are rational and have polynomial bit length after
clearing a common denominator across the input set. Rational
functions used for the substitution have presentations with
numerator and denominator of polynomial degree and polynomial
coefficient bit length.

\begin{lemma}\label{lem:sep}
Let $h=h_\alpha+zJ$, where $h_\alpha,J\in\Q(t)$, $J\ne0$,
$J$ is fixed, and $\alpha$ and $z$ are independent random
variables. The preceding bounds hold uniformly in $\alpha$. Suppose that at every root of
a monic squarefree $D_\alpha\in\Z[t]$ the function $h_\alpha$
has a simple pole and $J$ is regular. Suppose that for some
$\kappa>0$ and prime $p=N^{\Theta(1)}$ we have
\begin{equation}\label{eq:div}
 \Pr_\alpha\{\overline D_\alpha\mid T\}\le p^{-\kappa R}
 \quad\text{for every }0\ne T\in\F_p[t]\text{ of degree at most }C_1N ,
\end{equation}
where a bar denotes reduction modulo $p$. Let $z$ be uniform
on a finite set of at least $\exp(\kappa R\log N)$ distinct rationals.
For $C_0$ sufficiently large, any set $S$ of at most $e^{N^2}$
lists of pairs $(f_i,g_i)$ of polynomials of degrees at most
$C_1N$ satisfies
\[
 \E_{\alpha,z}\big(|S|-|L_{\alpha,z}(S)|\big)
       \le e^{-\Omega(N\sqrt{\log N})}|S|,
 \qquad
 L_{\alpha,z}((f_i,g_i)_i)=(f_i-hg_i)_i .
\]
\end{lemma}

\begin{proof}
Regard $S$ as a subset of $\Q^m$ by listing coefficients, with
$m$ local to this proof. We may suppose $S\ne\varnothing$.
Set
\[
 a=\lfloor\kappa R/4\rfloor,\qquad
 D=\lceil\exp(10N^2/a)\rceil.
\]
For large $N$ we have $\binom{D+a}a>|S|$, by the lower bound
$(D/a)^a$. Choosing $C_0$ large gives
$D^7\le\exp(\kappa R\log N)$, since $7\log D\sim
280N^2/(\kappa R)$. This is where the two scales
$N^2/R$ and $R\log N$ must be balanced.

\subhead{An ordering independent of the substitution}
For a nonempty subset $S_0\subseteq S$ and $x\in S_0$, let $T_x$ be the
common kernel of the differentials at $x$ of all polynomials
of degree at most $D$ vanishing on $S_0$. Some $T_x$ has
dimension less than $a$. Otherwise choose a linear map
$\pi:\Q^m\to\Q^a$ surjective on each of these finitely many
spaces. Each surjectivity condition is a nonempty open condition
given by minors, so such a map exists over the infinite field
$\Q$. Since the space of polynomials in $a$ variables of degree
at most $D$ has dimension $\binom{D+a}a>|S_0|$, a nonzero
polynomial of least degree vanishing on $\pi(S_0)$ has degree
at most $D$.
Pulling it back by $\pi$ shows that its differential vanishes
at every point of $\pi(S_0)$. Some first partial derivative
is nonzero in characteristic zero, contradicting minimality.
Related arguments using vanishing derivatives occur in the
proofs of the joints bounds of Guth and Katz
\cite[Section~5]{GK} and Kaplan, Sharir and Shustin
\cite[proof of Theorem~1]{KSS}. Starting with $S_0=S$, delete
such an $x$, record its space $T_x$ at that step, and repeat.

\subhead{The restrictions imposed by the poles}
Fix $\alpha$. For every $z$ the kernel of $L_{\alpha,z}$ lies
in the same rational linear subspace $U$. For each $i$
and each root $\xi$ of $D_\alpha$, the defining equations of
$U$ are
\[
 g_i(\xi)=0,\qquad
 f_i(\xi)=(\Res_{t=\xi}h_\alpha)\,g_i'(\xi).
\]
Here $\Res_{t=\xi}h_\alpha$ is the coefficient of
$(t-\xi)^{-1}$ in the Laurent expansion. The conditions follow
by comparing the pole and constant terms.
They are rational because the equations at conjugate roots are
included together. Every nonzero element of $U$ has a nonzero
polynomial entry divisible by $D_\alpha$. Take a nonzero $g_i$
if possible, and otherwise a nonzero $f_i$.

The projection of $T_x$ onto any one polynomial entry is a
rational subspace of dimension less than $a$. The integral
points in that subspace form a lattice of rank less than $a$,
so their reductions modulo $p$ number at most $p^a$. If an
entry as above occurs in $T_x\cap U$, scale that entry to a
primitive integral polynomial. It is still divisible in $\Z[t]$
by $D_\alpha$, by monicity, and its reduction is nonzero.
Since the spaces $T_x$ were fixed in advance, \eqref{eq:div}
gives
\begin{equation}\label{eq:good}
 \Pr_\alpha\{T_x\cap U\ne\{0\}\}\le N^{O(1)}p^{a-\kappa R}.
\end{equation}

\subhead{Interpolation on a coset}
Split $S$ into its intersections with cosets of $U$. Distinct
parts have disjoint images for every $z$. Fix a nonempty part
$C$ and let $b$ be the dimension of the space of functions on $C$ obtained by
evaluating polynomials of degree at most $mD$. We claim that $b$ is at least the number
of $x\in C$ with $T_x\cap U=\{0\}$.

Indeed put $e=\dim U$. At such an $x$, choose $e$ vanishing
polynomials from its deletion step whose differentials on $U$
are independent. In affine coordinates $w$ on the coset centred
at $x$, their column can be written $B(w)w$ by factoring one
coordinate from each monomial. The matrix $B(0)$ is invertible.
At every later point of $C$ the vector $w$ is nonzero and
$B(w)w=0$. Thus $\det B(w)$ has degree at most $e(D-1)$,
is nonzero at $x$ and vanishes at all those later points.
These polynomials extend to the ambient space by affine
coordinates and give a triangular evaluation matrix. When
$e=0$ the part is a singleton and the assertion is immediate.

\subhead{Varying the scalar}
Clear denominators independent of $z$ and list the coefficients
of the image of $x\in C$ as $u_x+zv_x$, where $u_x,v_x$ are
integral. The combined linear map $x\mapsto(u_x,v_x)$ is
injective, since $J\ne0$ first recovers all the $g_i$ from
$v_x$ and then all the $f_i$ from $u_x$. Hence the evaluation
rank through degree $mD$ in these combined coordinates is still
$b$. Choose a nonzero $b\times b$ minor $\Delta$ of the evaluation
matrix whose columns are monomials of degree at most $mD$.
Then
$\log|\Delta|\le bD N^{O(1)}$ by Hadamard's inequality, using
$\log b\le N^2$.

For a prime $\ell$ the rank lost by this minor modulo $\ell$
is at most the exponent of $\ell$ in $\Delta$, by Smith normal
form. The prime number theorem gives
$\sum_{D^2\le\ell\le2D^2}\log\ell\gg D^2$, where the sum is
over primes. Thus one such prime leaves rank
$b'\ge b(1-N^{O(1)}/D)$.

Over $\F_\ell(Z)$, with $Z$ indeterminate, the coordinates of
$w_x=u_x+Zv_x$ determine both original vectors by polynomials
of degree at most $\ell$ in $w_x$. Indeed, taking powers
entrywise, with $w_x^{[\ell]}$ denoting the vector of
$\ell$th powers, gives
\[
       v_x=\frac{w_x^{[\ell]}-w_x}{Z^\ell-Z},
       \qquad u_x=w_x-Zv_x .
\]
It follows that degree $mD\ell$ in $w_x$ suffices for evaluation
rank at least $b'$. Lift a witnessing minor by using the original integral
vectors. Its reduction modulo $\ell$ is nonzero, so it is a
nonzero polynomial in $\Z[Z]$ of degree at most $b'mD\ell$.
Working now over $\Q$, its order of vanishing at $Z=z$ is at least
$\max(0,b'-|L_{\alpha,z}(C)|)$. Indeed, subtract one row from
all others in each group of equal image rows. Summing the
orders at the distinct allowed values of $z$ gives
\[
       \E_z|L_{\alpha,z}(C)|\ge b'(1-mD\ell/D^7).
\]
We may choose the prime separately for each part because this
estimate averages over the same set of scalars. Summing over
the parts and using \eqref{eq:good}, the relative loss is at
most
\[
 N^{O(1)}\big(p^{a-\kappa R}+D^{-1}\big)
       =e^{-\Omega(N\sqrt{\log N})}.
\]
\end{proof}

To apply the lemma to \eqref{eq:poly}, isolate one variable $s$
and write each coefficient in the other variables as $f_i-sg_i$.
Clear a common denominator. After substituting for $s$, keep only
the distinct lists and proceed to the next variable. The losses
telescope. Independence allows the estimate at each step to be
used conditionally on all previous choices.

\section{Recovering short walks from the adjacency spectrum}
\label{sec:read}

The next construction recovers a prescribed number of moments
without assuming anything about the form of a competing graph.
Its input is a graph $C$ of order $m$ with $s$ marks, given by
the columns of $Z$. The parameters in this section are local.
In particular, $m$ denotes the order of $C$, and $R$ below is
a row index unrelated to \eqref{eq:R}. Later $C$ will contain the large graph $X$ and a smaller
auxiliary graph.

\begin{lemma}\label{lem:read}
Let $(C,Z)$ range over a family satisfying \eqref{eq:dense}
uniformly with $2\le s\le d=\lfloor m^{1/1000}\rfloor$. For all sufficiently
large $m$ and every choice of sizes in
\eqref{eq:parameters}--\eqref{eq:grid}, there is a connected
graph with distinguished vertices $w_1,\ldots,w_s$, depending
only on $m,s$ and the chosen sizes. Join each $w_i$ to all
vertices of the $i$th mark of $C$. Every graph cospectral
with the result admits the same construction with this ordered
attachment and some $(C',Z')$ of order $m$ satisfying
\[
              (Z')^T(C')^j Z'=Z^TC^j Z
                        \quad (0\le j\le d).
\]
The attachment has $6s$ vertices outside the $h$ prescribed
cliques, with $h$ defined in \eqref{eq:parameters}. Its marked
resolvent on the singletons $\{w_i\}$, computed before joining
it to $C$, is regular at $t=\pm1$ and vanishes at both points.
\end{lemma}

There are two stages to the proof. First we recognize the
cliques and their outside neighbours. The multiplicity of $-1$
alone gives too little information, so we use also the product
of the nonzero eigenvalues after shifting by one. Next we use
the eigenvalues near the clique orders as samples of a matrix
of rational functions. Although each sample supplies just
one scalar equation, varying the spacings between clique
orders will allow us to recover the off-diagonal entries as
well as the diagonal ones to the required accuracy.

\subsection{Placing the cliques}

Write $Z_i$ for the $i$th mark of $C$, using the same symbol for
a set and its indicator. Make $v_1,\ldots,v_s$ a clique. At
each $v_i$ attach the paths $v_iu_iu'_i$ and $v_ia_ib_iw_i$.
Join $w_i$ to the vertices in $Z_i$ as in Figure~\ref{fig:read}.
Put
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 L&=m^{1/10},& \delta&=L^{-1/2},& g&=L^3,& H&=L^4,\\
 D&=6(d+10),& J&=40D^2,& c&=(s+1)J,& h&=sc .
 \end{aligned}
\end{equation}
For each $i$ add $c$ disjoint cliques, joining every vertex of
each to $v_i$ and to no other outside vertex. Their orders are
indexed by a row $0\le R<c$ and a column $1\le i\le s$. Choose any real
$P\in[L^9,2L^9]$. For each pair $(R,i)$ take either the floor
or the ceiling of
\begin{equation}\label{eq:grid}
       P+RH+g\left(i+\tfrac14\ind{i=\beta_R}\right),
       \qquad \beta_R=R\bmod(s+1),
\end{equation}
and denote the result by $p_{Ri}$. The remainder $\beta_R$ lies
in $\{0,\ldots,s\}$ and is called the type of row $R$. In Figure~\ref{fig:read},
$K_{p_{Ri}}$ denotes the corresponding clique. We have
$s\le L^{1/100}$, $h=O(L^{1/25})$, $h^4\delta=o(1)$ and
$h^3H^2=o(P)$. The gap between successive rows is of order
$H$, while that between consecutive sizes within a row is of
order $g$. The small extra displacement in \eqref{eq:grid}
will distinguish off-diagonal entries of a resolvent.

\begin{figure}
\centering
\tikzset{clique/.style={draw=ink,line width=.6pt,fill=ink!3,
    rounded corners=2.5pt,minimum width=18mm,minimum height=7.2mm,
    font=\small,text=ink,inner sep=1.2pt}}
\begin{tikzpicture}
\node[point] (v) at (0,0) {};
\node[point] (u) at (0,1.22) {};
\node[point] (uu) at (1.42,1.22) {};
\node[point] (a) at (1.42,0) {};
\node[point] (b) at (2.84,0) {};
\node[point,draw=rust,fill=rust] (w) at (4.26,0) {};
\draw[edge line] (uu)--(u) (u)--(v) (v)--(a) (a)--(b) (b)--(w);
\node[label text] at (.28,.31) {$v_i$};
\node[label text,anchor=south] at (0,1.39) {$u_i$};
\node[label text,anchor=south] at (1.42,1.39) {$u'_i$};
\foreach \p/\name in {a/a,b/b,w/w}
  \node[label text,anchor=north] at ([yshift=-1.6mm]\p.center) {$\name_i$};
\node[clique] (k0) at (-3.14,1.24) {$K_{p_{0i}}$};
\node[clique] (k1) at (-3.14,.25) {$K_{p_{1i}}$};
\node[clique] (kl) at (-3.14,-1.29) {$K_{p_{c-1,i}}$};
\node[text=ink] at (-3.14,-.37) {$\vdots$};
\node[clique,minimum width=22mm] (others) at (0,-1.29) {$\{v_j:j\ne i\}$};
\foreach \p in {k0,k1,kl} \draw[edge line] (\p.east)--(v);
\draw[edge line] (others.north)--(v);
\draw[region] (5.45,-1.55) rectangle (9.00,1.55);
\node[label text] at (8.55,1.15) {$C$};
\node[mark set,minimum width=13mm,minimum height=22mm] at (6.65,0) {};
\foreach \dy in {-.63,0,.63}{
  \node[point,fill=teal,draw=teal] (z) at (6.65,\dy) {};
  \draw[new edge] (w)--(z);
}
\node[label text,text=teal] at (7.76,0) {$Z_i$};
\end{tikzpicture}
\caption{The two paths at $v_i$. Each line from a box to $v_i$
denotes all edges from that clique to $v_i$. The endpoint $w_i$
is joined to every vertex of $Z_i$ in $C$. We illustrate
$|Z_i|=3$ and omit edges within $C$ and the attachments at
the other $v_j$.}
\label{fig:read}
\end{figure}

Let $A$ denote the adjacency matrix of the resulting graph, $M=I+A$,
$S=\sum p_{Ri}$ and $Z_*=\prod p_{Ri}$, with both operations over all
$(R,i)$. Differences of coordinate vectors in each added clique lie in $\ker M$. On their orthogonal
complement each clique has one normalized indicator, with
diagonal $p_{Ri}$ and coupling $\sqrt{p_{Ri}}$ at $v_i$.
Eliminating these indicators contributes $Z_*$ to the determinant
and subtracts $c$ from each diagonal at $v_i$.

For $s$ triples with the first vertices coupled, the relevant
block, ordered by position in the triples, is
\[
        \begin{pmatrix}H_0&I&0\\ I&I&I\\0&I&I\end{pmatrix},
\]
where $H_0$ is an arbitrary $s\times s$ matrix. Subtracting
the last block row from the middle one and expanding gives
determinant $(-1)^s$. With a right-hand side supported on the
first block, the same row operation forces the first block
of the solution to vanish. Thus the upper left block of the
inverse is zero. Apply this elimination first to
$(v_i,u_i,u'_i)$ and then to $(w_i,b_i,a_i)$ in
Figure~\ref{fig:read}. The remaining matrix is $I+C$.
By \eqref{eq:dense} we obtain
\begin{equation}\label{eq:pdet}
      \dim\ker M=S-h,\qquad
      \left|\prod_{j:\,\lambda_j(M)\ne0}\lambda_j(M)\right|=Z_* ,
\end{equation}
where eigenvalues are counted with multiplicity. On the
attachment alone, let $A_{\mathrm{att}}$ be its adjacency matrix.
In $tI-A_{\mathrm{att}}$ remove the clique differences, which are
orthogonal to every $e_{w_i}$. The remaining clique diagonals
$t+1-p_{Ri}$ are nonzero at $t=\pm1$ since $p_{Ri}>2$.
At either value the two final coordinates of each triple have
diagonal $t$ and mutual entry $-1$. Their equations again
force the first coordinate to vanish for a right-hand side
supported on the first coordinates. The triple determinant
is $-t$ in the scalar case, independently of the first
diagonal. Applying this twice gives a nonsingular restriction
and a zero inverse block on the $w_i$. This proves the
resolvent assertion of Lemma~\ref{lem:read}.

\subsection{Locating the eigenvalues near the clique orders}

Let $B$ denote $M$ with the $S$ clique vertices deleted. Its
largest eigenvalue is asymptotic to $m/2$ and all its other
eigenvalues have modulus $O(L^6)$ by \eqref{eq:dense} and the
coupling bound $O(\sqrt{ms}+s)$ in operator norm. Restoring
the clique couplings costs at most $\sqrt S=o(\sqrt m)$ in
operator norm. Weyl's inequalities therefore give one eigenvalue
$\Lambda\sim m/2$ of $M$, then $h$ eigenvalues $\alpha_\ell\sim P$
and all remaining eigenvalues of modulus at most $T$, where
$T=O(L^6)$.
Also
\begin{equation}\label{eq:perron}
          \one^TM\one=\tr M^2\sim m^2/2 .
\end{equation}
The equality holds for every shifted adjacency matrix and the
estimate follows since the graph has $m+o(m)$ vertices and $C$
is induced.

For now allow any assignment of the prescribed cliques to single
vertices of a residual shifted adjacency matrix $B$ with the
preceding spectral bounds. Index the cliques by $\ell$, write their sizes as $p_\ell$
and use $i$ for an assigned vertex. For $t\sim P$ define
\[
 I+E(t)=t[(tI-B)^{-1}]_{\mathrm{assigned}},\qquad
 \omega_\ell(t)=\frac1{t-p_\ell}-\frac1t,\qquad
 W_i(t)=\sum_{\ell\ \text{assigned to}\ i}\omega_\ell(t).
\]
The subscript denotes restriction to the distinct assigned
vertices. From
\[
 t(tI-B)^{-1}=I+B/t+B(tI-B)^{-1}B/t
\]
we have $\max_{i,j}|E_{ij}|\ll m/P^2$, since
$\norm{Be_i}^2=O(m)$ and the resolvent norm is $O(1/P)$.
Away from the sizes $p_\ell$, elimination of the clique
indicators shows that $t$ is an eigenvalue exactly when
\[
                   y=\diag(W_j)(I+E)y
\]
has a nonzero solution $y$ indexed by the distinct assigned vertices.
Indeed, the diagonal correction at $i$
in $tI-B$ is $\sum_{\ell\ \text{at}\ i}p_\ell/(t-p_\ell)=tW_i$.

Consider the interval of radius $1/2$ about $p_\ell+1$ for a
clique assigned to $i$. The sum of the absolute values of all
other weights is $O(\log m/g)$ by the spacing. Let $U$ be the set of
other assigned vertices and let
$\Delta=\diag(W_j/(1-W_j))_{j\in U}$. On $U$ the system is
invertible after moving the unknown terms to the left, since
$\norm{E_{UU}\Delta}_\infty=o(1)$ in the maximum row-sum norm.
We can normalize $y_i=1$, obtaining
\begin{equation}\label{eq:read}
 y_U=\Delta(I-E_{UU}\Delta)^{-1}E_{Ui},\qquad
 W_i^{-1}-1=E_{ii}+E_{iU}y_U .
\end{equation}
The last term is $O((m/P^2)^2\log m/g)$. The left side of the
scalar equation has opposite signs, bounded away from zero, at
the two endpoints. All terms are continuous there and throughout
the interval. Thus there is a root in each interval, accounting
for all $h$ intermediate eigenvalues. In particular,
\begin{equation}\label{eq:shift}
 \alpha_\ell=p_\ell+1+O(\log m/g),\qquad
 \sum_{\substack{j\ne\ell\\ j\ \text{at}\ i}}\omega_j(\alpha_\ell)
             =1-\omega_\ell(\alpha_\ell)+O(m/P^2).
\end{equation}

In the constructed graph the sum on the left for row $R$ is
\[
 \frac{\mathcal H_R-\mathcal H_{c-1-R}}{H}
        +O(g/H^2+c/P),\qquad
 \mathcal H_j=\sum_{a=1}^j1/a,\quad \mathcal H_0=0.
\]
Indeed sizes in the same column differ from their nominal
separation by $O(g)$, and the errors sum with weights $1/a^2$.
As $c$ is even, the main term has modulus at least $1/(cH)$.
This dominates the error terms, $m/P^2$ and $1/P$. The value
$\alpha_\ell=p_\ell+1$ is therefore impossible in
\eqref{eq:shift}. No intermediate eigenvalue is integral.

\subsection{Forcing repeated columns}

Consider an arbitrary cospectral graph and use $M$ now for its
shifted adjacency matrix. Both \eqref{eq:pdet} and \eqref{eq:perron}
still hold. Write $\Pi=FF^T$ for the orthogonal projection onto
$\im M$, where the columns of $F$ are orthonormal, and put
$x_i=\Pi_{ii}$. We have $0<x_i\le1$ since $M_{ii}=1$.

We use the inclusion formula for the determinantal probability
measure associated with a projection
\cite[formula~(1.1) and Theorem~5.1]{Lyons}. A \emph{column basis}
is a set of indices of columns forming a basis of $\im M$.
For a set $J'$ of $\rank M$ indices,
\[
       |\det M[J',J']|=Z_*\det\Pi[J',J'].
\]
This follows by diagonalizing $M$ on $\im M$. The quantities
$\det\Pi[J',J']$ sum to one and give a probability measure on
the column bases of $M$. For any set $R$ of indices,
$\Pr\{R\subseteq J'\}=\det\Pi[R,R]$. Indeed expand
$\det(F^T\diag(1+z_i)F)$ first by Cauchy--Binet and then by
the determinant lemma, and compare the coefficient of
$\prod_{i\in R}z_i$. Each basis has nonzero integral principal
determinant. Hadamard's inequality gives
$1\le Z_*\prod_{i\in J'}x_i$. Average the logarithm to find
\begin{equation}\label{eq:entropy}
       \sum_i -x_i\log x_i\le\log Z_*,
       \qquad\sum_i(1-x_i)=S-h .
\end{equation}

Let $u$ be the nonnegative unit eigenvector for $\Lambda$.
By \eqref{eq:perron} the Rayleigh quotient of the normalized
all-ones vector is $(1-o(1))\Lambda$. The gap to the next
eigenvalue implies that $u$ is within $o(1)$ of that vector in
norm. The eigenvector equation gives $\norm{u}_\infty=O(m^{-1/2})$.

We first prove
\begin{equation}\label{eq:xminus}
               x_i\ge x_-=(1-\delta^2)/P\quad\text{for all }i .
\end{equation}
It suffices to consider $x_i\le 2/P$. From $M_{ii}=1$ and
the lower bound $-T$ for its eigenvalues we have
$\Lambda u_i^2\le1+Tx_i$. The number $d_i$ of ones in column
$i$ satisfies
\[
 d_i=(M^2)_{ii}\le \Lambda^2u_i^2+O(P)
                      \le(1/2+o(1))m .
\]
On any set of this size the squared mass of $u$ is at most
$1/2+o(1)$ by the norm comparison. Cauchy--Schwarz on the
support of the column gives
$\Lambda^2u_i^2\le (1/2+o(1))d_i$. Substitution in the first
inequality gives $d_i=O(P)$. Applying the eigenvector equation
again yields $u_i=O(P/m^{3/2})$. By \eqref{eq:shift},
\[
       1\le O(P^2/m^2)+(P+O(hH))x_i .
\]
Both $P^2/m^2$ and $hH/P$ are $o(\delta^2)$, proving
\eqref{eq:xminus}.

Set $x_+=(1+\delta)/P$ and $\mathcal I=\{i:x_i\le x_+\}$.
The increasing function $\phi(x)=-x\log x/(1-x)$, extended
by continuity at one, has derivative asymptotic to $\log P$
on $[x_-,x_+]$. By \eqref{eq:entropy},
\[
 \frac{\delta\log P}{2P}\sum_{i\notin\mathcal I}(1-x_i)
 \le\log Z_*-(S-h)\phi(x_-)=O(h\delta^2\log P).
\]
For the last estimate use $S=hP+O(h^2H)$ and
$\log Z_*=h\log P+O(h^2H/P)$. It follows that
$\sum_{i\notin\mathcal I}(1-x_i)=O(h\delta P)=o(P)$, whence
$\sum_{i\in\mathcal I}x_i\ge x_-(S-h-o(P))\ge h-o(1)$.
The eigenvalues of a principal submatrix of a projection lie
in $[0,1]$. Its trace thus shows that $\mathcal I$ contains
$h$ independent rows of $F$. Let $R$ index any such rows.

By the inclusion formula and integrality,
\begin{equation}\label{eq:basis}
 1\le \sum_{J'\supseteq R}|\det M[J',J']|
      =Z_*\det\Pi[R,R]\le Z_* x_+^h=1+o(1),
\end{equation}
where the sum is over bases. Thus $R$ extends to exactly one
basis, whose principal minor has absolute value one.
For distinct $i,j\in R$, applying the determinant bound first
to their two-by-two block gives
$\det\Pi[R,R]\le(x_i x_j-\Pi_{ij}^2)x_+^{h-2}$.
It follows from \eqref{eq:basis} that
$\Pi_{ij}=o(P^{-1})$ uniformly.

The positive part of $M-P\Pi$ in its spectral decomposition has
diagonal at most $\Lambda u_i^2+O(hH)x_i=o(1)$ on $R$. Its
negative part also has diagonal $o(1)$ there, since
$1-Px_i=o(1)$. Cauchy--Schwarz for each of these positive
semidefinite parts now gives $M_{ij}=o(1)$ for $i\ne j$ in $R$.
Integrality implies $M[R,R]=I_h$.

Express any column outside the unique basis in that basis.
Every nonzero coefficient would allow the corresponding basis
column to be exchanged, so only columns in $R$ can occur.
Restriction to $R$ gives a binary coefficient vector $v$.
By symmetry the diagonal entry at the new column is $v^Tv=1$.
Thus it repeats one of the columns in $R$.

The resulting $h$ classes, including the representatives,
are mutually nonadjacent cliques. Their sizes $s_1\ge\cdots\ge s_h$
sum to $S$ because there are $S-h$ nonbasis columns. Each basis
chooses one representative per class and all remaining independent
columns. All such choices have principal determinant of absolute
value one. Summing over bases gives $\prod s_i=Z_*$. The class
differences already account for the whole kernel in
\eqref{eq:pdet}. Hence $x_v=1/s_i$ on class $i$ and
$s_i=P(1+O(\delta))$.

\subsection{Recovering sizes and neighbours}

For now, use $i$ to index the classes. Let $a_i$ be the
number of common neighbours of class $i$ outside the class
and let $e_i^*$ be its normalized indicator. We have
$a_i\ge1$, since an isolated class would give an integral
eigenvalue $s_i\sim P$. At its representative $v$ the preceding
bounds give
\[
 s_i+a_i\le\Lambda^2u_v^2+(P+O(hH))^2/s_i=P(1+O(\delta)).
\]
In particular $a_i=O(\delta P)$. The Perron vector is constant
on the class, so $(\Lambda-s_i)u_v=O(a_i/\sqrt m)$.

Order the original sizes $p_i$ decreasingly and use the
corresponding order for the $\alpha_i$. The cubic
$q(x)=x^2(x-P)/P^2$ is nonpositive for $x\le P$, and increasing
above $P$. By \eqref{eq:shift} and $h^3H^2=o(P)$,
\[
                    q(\alpha_i)=p_i+1-P+o(1/h).
\]
All the $\alpha_i$ exceed $P$. On the other hand, multiplying
out on the class indicator gives
\begin{align*}
 (e_i^*)^T q(M)e_i^*
   &\ge \frac{s_i^2(s_i-P)+s_i(2s_i-P)a_i}{P^2}\\
   &\ge s_i-P+(1-O(\delta))a_i.
\end{align*}
Indeed $\norm{Me_i^*}^2=s_i^2+s_ia_i$ and the cubic moment
is at least $s_i^3+2s_i^2a_i$ by dropping the nonnegative
outside block. For the last inequality use
$(s_i-P)(s_i^2/P^2-1)\ge0$.
The Perron contribution is
$q(\Lambda)s_i u_v^2=O(a_i^2/P)=O(\delta a_i)$.

Sum over the first $j$ indicators. For each intermediate
eigenvector the sum of squared projections is at most one,
and their total over all intermediate eigenvectors is at most
$j$. The largest possible weighted sum thus uses the $j$ largest
values of $q(\alpha_i)$. We obtain
\begin{equation}\label{eq:major}
 \sum_{i=1}^j\big(s_i-P+(1-O(\delta))a_i\big)
        \le\sum_{i=1}^j(p_i+1-P)+o(1).
\end{equation}
At $j=h$ the sizes cancel. Since $h\delta=o(1)$, the bound
$\sum_i a_i\le h+o(1)$ forces $a_i=1$ for every $i$.
For each $j$ integrality in \eqref{eq:major} now gives
$\sum_{i\le j}s_i\le\sum_{i\le j}p_i$. Equality of the products
and summation by parts yield
\[
  0=\sum_i\log(p_i/s_i)\le\sum_i(p_i-s_i)/s_i\le0 .
\]
The strict inequality $\log x<x-1$ for $x\ne1$ forces
$s_i=p_i$ for every $i$.

Remove the clique couplings in the competing graph. This changes
the norm by at most $\sqrt S$. The separated clique blocks account
for the $h$ intermediate eigenvalues, so the residual $B'$ has
the same large gap as $B$, by Weyl's inequalities. Thus
\eqref{eq:read} and \eqref{eq:shift} apply to its assignment.

Two sizes in a row cannot share an outside neighbour. At the
largest size in such a group the other terms from the row in
\eqref{eq:shift} are positive and contribute at least a constant
times $1/(sg)$. All other rows together contribute in absolute
value $O(s\log m/H+h/P)=o(1/(sg))$. The corresponding sum in
the original graph is $O(\log m/H+c/P)$, a contradiction.

Name the neighbours in row zero from left to right. Induct on
the column $i$ of this row. Once the earlier columns have been
assigned, the original neighbour of $p_{0i}$ uses the smallest
available size in every later row. At $t=\alpha_{0i}$ the
weight of every later size is negative and increases with the
size. Replacing a smallest available size by a larger one
increases the sum by $\gg g/(cH)^2$. Omitting a row increases
it by $\gg1/(cH)$. Both changes exceed the error $O(m/P^2)$
in \eqref{eq:shift}, and no decrease is possible. Thus every
row has the prescribed assignment. We have recovered the
vertices $v_i$ in their given order.

\subsection{From the sampled eigenvalues to exact moments}

We next recover the full matrix of short walk counts at the
$v_i$ in the residual graph. We use primes for quantities in
the competing graph. From now on the weights $W_i$ agree in
the two graphs. Let $\alpha_{Ri}$ be the eigenvalue in the interval of
radius $1/2$ about $p_{Ri}+1$. Each sample $t=\alpha_{Ri}$
supplies one scalar identity. We first obtain degree bounds at the $v_i$,
then use the variation with $\beta_R$ to extract the off-diagonal
information.

For a sample in column $i$, set
\[
 r_i(t)=tE_{ii}(t)-1
       =(Be_i)^T(tI-B)^{-1}Be_i,
\]
where $e_i$ is the coordinate at $v_i$. Comparing the two
equations \eqref{eq:read} gives
\[
  |r_i(t)-r'_i(t)|\ll P(m/P^2)^2\log m/g .
\]
For two samples $a<b$ in this column at distance at least $H/2$,
\[
 \frac{r_i(a)-r_i(b)}{b-a}
         =(Be_i)^T(aI-B)^{-1}(bI-B)^{-1}Be_i .
\]
This is $O(s/P^2)$ in the original since $\norm{Be_i}^2=O(s)$.
For $B'$ all products $(a-\lambda)(b-\lambda)$ are positive
and $O(m^2)$, since both samples lie in the same spectral gap.
The analogous expression is at least a constant times
$\norm{B'e_i}^2/m^2$. We conclude that
\[
 \norm{B'e_i}^2\ll
 m^2\big(s/P^2+m^2\log m/(P^3gH)\big)=O(L^7).
\]
The expansion defining $E$ therefore gives, in both graphs
at every sample,
\begin{equation}\label{eq:leading}
                     PE_{ij}=B_{ij}+O(L^{-2}).
\end{equation}
Here replacing $t$ by $P$ in the leading factor costs
$O(hH/P)$, and the resolvent remainder costs $O(L^7/P)$.

Let $y,y'$ be the normalized solutions in \eqref{eq:read}
at a common sample in column $i$. Symmetry and the common
diagonal matrix of weights give
\[
 (y')^T(I+E)y
 =(y')^T(I+E')\diag(W_j)(I+E)y=(y')^T(I+E')y .
\]
In particular,
\begin{equation}\label{eq:bilinear}
                         (y')^T(E-E')y=0.
\end{equation}
Call $\alpha_{Ri}$ a sample of type $(i,b)$ if $\beta_R=b$.
We use only types with $b\ne i$, including $b=0$.
For $j\ne i$ put
\[
            \theta_{ij}(b)=
           \left(i-j-\tfrac14\ind{j=b}\right)^{-1}.
\]
Figure~\ref{fig:offsets} shows why the small displacement in
\eqref{eq:grid} is useful. For a fixed $i$, the rows of types
$0$ and $j\ne i$ give the same coefficients except at $j$.
To compare the two types we first need estimates uniform in
the sampling point.

\begin{figure}
\centering
\begin{tikzpicture}
\foreach \x in {0,2.35,4.70,7.05}
  \draw[draw=ink!35,densely dotted] (\x,.15)--(\x,-1.51);
\foreach \y/\b in {0/0,-1.36/3}{
  \node[label text,anchor=east] at (-.52,\y) {$\beta_R=\b$};
  \draw[edge line,ink!65] (-.20,\y)--(7.25,\y);
  \foreach \x in {0,7.05} \node[point] at (\x,\y) {};
  \node[open point,draw=rust,very thick,minimum size=6.8pt] at (2.35,\y) {};
}
\draw[bridge] (4.70,0)--(5.2875,-1.36);
\node[label text,text=rust,anchor=west] at (5.16,-.65)
  {$+\tfrac14$};
\foreach \x/\y in {4.70/0,5.2875/-1.36}
  \filldraw[teal] (\x,\y) ++(-.085,-.085) rectangle ++(.17,.17);
\foreach \x/\v in {0/1,2.35/2,4.70/3,7.05/4}
  \node[label text,anchor=south] at (\x,.13) {$\v$};
\foreach \x/\v in {0/1,2.35/2,5.2875/{3+\tfrac14},7.05/4}
  \node[label text,anchor=north] at (\x,-1.49) {$\v$};
\node[label text,anchor=west] at (7.76,0) {$\theta_{23}(0)=-1$};
\node[label text,anchor=west] at (7.76,-1.36) {$\theta_{23}(3)=-4/5$};
\end{tikzpicture}
\caption{Two rows of \eqref{eq:grid} for $s=4$, before rounding.
In each row we subtract $P+RH$ and divide by $g$. For a sample in
column $2$ (open circle), shifting column $3$ (square) changes
only $\theta_{23}$ among the coefficients $\theta_{2j}$.}
\label{fig:offsets}
\end{figure}

The term in $W_j$ from this row is
$\theta_{ij}(b)/g+O(g^{-2}+P^{-1})$ and the other rows contribute
$O(\log m/H+c/P)$. Substitution into \eqref{eq:read}, using
\eqref{eq:leading}, gives
\begin{equation}\label{eq:vector}
            Pg\,y_j=B_{ji}\theta_{ij}(b)+O(\delta).
\end{equation}
Indeed replacing $W_j/(1-W_j)$ by $W_j$ costs $O(1/g)$ after
scaling, the other rows cost $O(g\log m/H+gc/P)$, and all terms
after the first in the inverse series cost $O(\log m/(Pg))$.
Each is $O(\delta)$. The same estimate holds with primes.

\subhead{A short interval of interpolation}
Use the variable $x=P/t$. Let $\mu,\mu'$ be the largest
eigenvalues of $B,B'$. To cancel their poles put
\[
 F(x)=(1-\mu x/P)(1-\mu' x/P)\big(E(P/x)-E'(P/x)\big),
 \qquad
 \Phi_{ii}=F_{ii},\qquad \Phi_{ij}=F_{ij}/(Pg)\quad(i\ne j).
\]
All entries are regular for $|x-1|\le L^2$ and bounded there
by $O(m)$. Indeed $I+E$ is the restriction of
$(I-xB/P)^{-1}$. For the nonleading eigenvalues
$|\lambda x/P|=O(L^{-1})$ on the disk. Each cancelling factor
has size $O(L^3)$, and after cancellation the leading
term is a projection multiplied by the other factor. The
resulting bound is $O(L^6)=O(m)$.

Let $I_0=[P/(P+cH),1]$, of length $\rho=cH/(P+cH)$.
The samples in the $x$ variable belong to this interval by
\eqref{eq:grid} and \eqref{eq:shift}. Let $Q_{ij}$ be the
Taylor polynomial of $\Phi_{ij}$ at one through degree $D$.
Cauchy's estimate for the Taylor coefficients gives a uniform
error on $I_0$ at most
\[
                   \eta=Cm(\rho L^{-2})^{D+1}.
\]
Write $\norm{q}_{\infty,I_0}=\sup_{x\in I_0}|q(x)|$ and set
$A_*=\max_{i,j}\norm{Q_{ij}}_{\infty,I_0}$. At $x=P/\alpha_{Ri}$
for a sample of type $(i,b)$ with $b\ne i$, equations \eqref{eq:bilinear} and \eqref{eq:vector}
give
\begin{equation}\label{eq:separate}
 \left|Q_{ii}+\sum_{j\ne i}(1+B'_{ij})\theta_{ij}(b)Q_{ij}\right|
       \ll s(\delta A_*+\eta).
\end{equation}
Here $B_{ij}=1$ for distinct original $v_i,v_j$. Terms in
which both indices differ from $i$ are
$O(s^2(A_*+\eta)/(Pg))$ by \eqref{eq:vector} and the definition
of $\Phi$.

For each fixed $(i,b)$ there are $J$ samples, one in every
$s+1$ rows. Every point of $I_0$ is within $3\rho/J$ of one
of these samples. This follows from \eqref{eq:grid} since
$sg=o(H)$ and the derivative of $P/t$ has magnitude
$(1+o(1))/P$ throughout the sampling interval.
For every real polynomial $q$ of degree at most $D$, rescaling
Markov's inequality \cite[Theorem~5.1.8]{BE} from $[-1,1]$ to
$I_0$ gives
\[
       \norm{q'}_{\infty,I_0}\le
          \frac{2D^2}{\rho}\norm{q}_{\infty,I_0}.
\]
Apply this to the entire polynomial inside the absolute value
in \eqref{eq:separate}. Its supremum norm is at most its maximum
absolute value on the samples of that type plus $6D^2/J$ times
the supremum norm. Since $6D^2/J<1/2$, the bound extends to the
whole interval with a factor of at most two.

For $j\ne i$ subtract the expression at $b=0$ from that at
$b=j$. Only the coefficient of $Q_{ij}$ changes, by at least
a constant times $s^{-2}$ in modulus. Thus each off-diagonal
norm is $O(s^3(\delta A_*+\eta))$, and substitution back into
\eqref{eq:separate} gives $A_*\ll s^4(\delta A_*+\eta)$.
Since $s^4\delta=o(1)$, it follows that $A_*\ll s^4\eta$.

\subhead{Returning to the origin}
Interpolate each $Q_{ij}$ at $D+1$ equally spaced points of
$I_0$. On $|x|\le1$ the sum of the absolute values of the
Lagrange basis polynomials is bounded by
\[
       (2D/\rho)^D\sum_{j=0}^D\frac1{j!(D-j)!}
          \le(4e/\rho)^D .
\]
The factor $\rho^{-D}$ is cancelled by the Taylor error at
the samples. On this disk the Taylor tail itself is bounded
by $O(m(2L^{-2})^{D+1})$. Undoing the off-diagonal scaling gives
\[
     \max_{i,j}\sup_{|x|\le1}|F_{ij}(x)|
         \le m^4(C L^{-2})^D=o(P^{-(d+10)}),
\]
since $D=6(d+10)$, $m=L^{10}$ and $P\le2L^9$.
If $j\le d+10$ were the first order at which the restrictions
of $B^j$ and $(B')^j$ to the $v_i$ differed, the coefficient of
$x^j$ in some entry of $F$ would be a nonzero integer multiple
of $P^{-j}$, by the power series for $(I-xB/P)^{-1}$. The factors
cancelling the leading poles have constant coefficient one.
This contradicts Cauchy's estimate. Binomial inversion now
removes the shift from $B$ and $B'$.

\subsection{Deleting the distinguished vertices}

The first moments force the $v_i$ to form a clique. For any set
$U$ of vertices in a graph with adjacency matrix $A_0$, let $V$
be the set of remaining vertices, $A_1=A_0[V,V]$ and
$E_1=A_0[V,U]$. In formal power series,
\begin{equation}\label{eq:delete}
 \left([(I-zA_0)^{-1}]_{UU}\right)^{-1}
 =I-zA_0[U,U]-z^2 E_1^T(I-zA_1)^{-1}E_1 .
\end{equation}
The series being inverted has constant term $I$, so exact
coefficients through a given degree determine its inverse
through the same degree. Deleting the $v_i$ therefore gives
the moments of their remaining neighbourhoods through $d+8$.

For $i\ne j$ the cross moments of the neighbourhoods of $v_i$
and $v_j$ vanish through order five. Hence their distance is at least six,
since a walk of any shorter length would give a positive
entry. For the neighbourhood of $v_i$ with indicator $z_0$, the first
five diagonal moments are $2,0,2,0,3$. Indeed its first two
images in the original residual graph are $e_{u'_i}+e_{b_i}$
and $e_{u_i}+e_{a_i}+e_{w_i}$. The zeroth and first moments show that the neighbourhood
consists of two nonadjacent vertices. As $\norm{A_1z_0}^2=2$, the first neighbours
are two distinct vertices, each hit once. Both vertices of the
independent pair have degree one in the remaining graph. Otherwise
one has degree two and its coordinate alone contributes four
to $\norm{A_1^2z_0}^2=3$. The third moment makes the two first
neighbours nonadjacent. The fourth then allows exactly one
edge from these neighbours to a new vertex. This forces an
isolated edge $u_iu'_i$ and a path $a_ib_iw_i$ with only $w_i$
free to have further neighbours. The distance bound separates
the paths and excludes even an edge $w_iw_j$ for $i\ne j$.

Subtract the isolated-edge contributions, which are known
at every order. Delete in turn the sets of vertices $a_i$,
$b_i$ and $w_i$ using \eqref{eq:delete}. This costs six more
orders and recovers the moments of the marks on $C$ through
order $d+2$, which suffices.
This proves Lemma~\ref{lem:read}.\hfill$\square$

\section{Realizing signed matrices in a simple graph}
\label{sec:cells}

Our next graph realizes a prescribed signed matrix on an
invariant subspace. We must be able to recognize the graph from
short marked walks, even though the marks have zero projection
onto that subspace.

\subsection{The matrices to be realized}

By a \emph{signed matrix} here we mean a symmetric matrix $S$
with zero diagonal and entries in $\{0,1,-1\}$.
Index its rows by $(j,r)$ with $0\le j<B$ and $1\le r\le b$,
where $B\ge3$ and $b\ge1$ are integers. Thus $S$ has order $bB$. We call $j$ the block index and $r$ the position
within a block. We impose the following restrictions.
\begin{itemize}
\item A fixed nonzero entry joins different positions in the same block
or goes from one position to a different one in the next block.
Fixed entries repeat, with possible exceptions at the ends.
For an entry inside a block, its value is constant on the
interior blocks $1,\ldots,B-2$ and may be prescribed separately
at $0$ and $B-1$. An entry between consecutive blocks is constant
for source indices $0,\ldots,B-2$ and target indices $1,\ldots,B-1$.
We refer to the index sets on which fixed entries are prescribed
as their domains.
\item Each block also contains rectangular arrays between
disjoint sets of positions, together with their transposes.
For each array there is a fixed template $D$ with entries
in $\{0,1,-1\}$. The array in a given block is obtained by
permuting the rows of its template. Different arrays have disjoint position sets. No unordered
pair of positions is used in more than one way, counting also
the position pairs used between successive blocks.
\item The choices in a block are specified by a fixed system
of linear equations in $O(b^2)$ binary variables, identical
in every block. They include the entries of the permutation
matrices and the indicators of each of the signs $+1,-1$ for
every array entry. For a zero entry both indicators are zero.
The equations are over $\Q$, so row and
column sums one enforce permutations. Several permutations
can be required to agree.
\end{itemize}

Fix nonzero indicator columns $\ell_1,\ldots,\ell_k$ of length
$bB$, supported on the two end blocks. Use each within-block position
$r$ at most once across all selected coordinates. For a square matrix $D$ put
\[
             \wh D=\begin{pmatrix}D&I&0\\I&0&I\\0&I&0\end{pmatrix}.
\]
For a graph this attaches a pendant path of two new vertices
to each vertex. We call the three copies the base and the first
and second levels.

\begin{lemma}\label{lem:cells}
Fix the templates, equations and end selections above.
For every allowed choice of the binary variables there is a connected graph $T$ of order
$O(bB)$ and maximum degree $O(b)$ with disjoint indicator columns
$x_1,\ldots,x_k$. There is an isometry $J:\R^{bB}\to\R^{|T|}$
such that $TJ=J(4S)$ and $J^Tx_i=\ell_i/4$. On $\wh T$ there
are $O(b^2+b\log B)$ marks $Z$, orthogonal to the three copies
of $\im J$, with the following properties.
\begin{enumerate}
\item On the orthogonal complement of those copies the
characteristic polynomial is independent of the choices.
The projections of the $x_i$, extended by zero, onto this
complement are fixed linear combinations of the columns of $Z$.
\item Join $\wh T$ to any $(X,Y)$ by the block
$\sum_i x_iY_i^T$, with $Y_i$ the columns of $Y$, and let $C$
denote the resulting graph. Extend $Z$ and $Y$ by zero to $C$.
Every marked graph of the same order with the same moments as
$(C,[Z,Y])$ through order two has
this form, including all the prescribed marks, with some allowed
choices and some $(X',Y')$.
\item The moments of $[Z,Y]$ in $C$ through order $O(b)$ determine
$R_{\wh T,Z}$. If $b\le N^{1/10000}$ and $bB\le N$, this
resolvent takes at most $\exp(o(N))$ values for a fixed system.
\end{enumerate}
\end{lemma}

The moments through order two need not determine all the
binary choices. Section~\ref{sec:assembly} shows how to recover
the required choices from the spectrum.

\subsection{The graph on the base}

Replace each position by an independent set of sixteen vertices,
called a \emph{cell}, indexed by $g\in\F_2^4$. Identify the integers
$0,\ldots,15$ with their four binary digits, with the units bit corresponding
to $1$. Addition of labels and the dot product are taken over
$\F_2$. Define the characters $\chi_j$ and sign functions
$\sigma,q_{ij}$ by
\[
 \chi_j(g)=(-1)^{j\cdot g},\qquad \sigma=\chi_1,\qquad
 q_{ij}=\tfrac12(\sigma+\chi_i+\chi_j-\sigma\chi_i\chi_j).
\]
The last function is the majority of three signs. For a nonconstant
character $\chi$ the two $\chi$-halves are the sets where it takes
the values $+1$ and $-1$. For a sign function $q$ define a
$16\times16$ matrix by $[q]_{gh}=(1+q(g+h))/2$. For each entry
of $S$ use the following block between its two cells.
Unspecified pairs of cells have no edges.
\[
\begin{array}{@{}lcccl@{}}
\toprule
 &+1&-1&0&\text{other nonconstant characters}\\
\midrule
\text{fixed entry}&[q_{2,4}]&[-q_{2,4}]&0& 2,4,7\\
\text{array entry}&[q_{3,8}]&[-q_{3,8}]&[\chi_6]& 3,8,10,6\\
\bottomrule
\end{array}
\]
Characters diagonalize these matrices, since their entries
depend on $g+h$. In fact the eigenvalue of $[q]$ on $\chi_a$ is
$\tfrac12\sum_{g\in\F_2^4}(1+q(g))\chi_a(g)$.
A fixed zero entry gives the zero block, whereas a zero array
entry gives $[\chi_6]$. Each nonzero block has row sum eight. On
$\sigma$ its eigenvalue is four times the signed entry. Other
than the constant character and $\sigma$, the only characters
with nonzero eigenvalues are listed in the last column. In
particular the two lists are disjoint. Each row of a nonzero
block takes both binary values on each half $\{\sigma=\pm1\}$.
For the majority functions this follows from the independence
of the three characters involved. For $[\chi_6]$ it follows
from the independence of $\chi_6$ and $\sigma$.

In each block add a path $h_j,g_j,k_j$ and, when $j+1<B$, add
$k_jh_{j+1}$. For each $\chi$ in
$\mathcal C=\{\chi_3,\chi_8,\chi_{10},\chi_6\}$ add two vertices
$v_{j,\chi,+},v_{j,\chi,-}$, joining each to its corresponding
$\chi$-half in every cell of the block. Match the pair for
$\chi_3$ to each other pair by equal signs. Join $h_j$ to all
eight of these vertices and to all cell vertices in block $j$.
There are no further edges. Figure~\ref{fig:cell} shows
these extra vertices and their incidences with a cell. Thus $T$
has $(16b+11)B$ vertices, is connected and has maximum degree $O(b)$.

\begin{figure}
\centering
\tikzset{pair vertex/.style={circle,inner sep=0pt,minimum size=6mm,
      line width=.65pt,font=\footnotesize}}
\begin{tikzpicture}
\node[open point] (kp) at (-1.22,1.53) {};
\node[point] (hj) at (0,1.53) {};
\node[point] (gj) at (.95,1.53) {};
\node[point] (kj) at (1.90,1.53) {};
\node[open point] (hn) at (3.05,1.53) {};
\draw[edge line] (kp)--(hj) (hj)--(gj) (gj)--(kj) (kj)--(hn);
\foreach \pt/\lab in {kp/{k_{j-1}},hj/{h_j},gj/{g_j},kj/{k_j},hn/{h_{j+1}}}
  \node[label text,anchor=south] at ([yshift=1.1mm]\pt.center) {$\lab$};
\foreach \side/\sgn/\colour in {-1/+/teal,1/-/rust}{
  \node[pair vertex,draw=\colour,fill=\colour!5,text=\colour]
     (centre) at (\side*2.78,-.94) {$3^{\sgn}$};
  \draw[edge line] (hj)--(centre);
  \foreach \a/\b in {8/.81,10/-.60,6/-1.87}{
     \node[pair vertex,draw=\colour,fill=\colour!5,text=\colour]
        (leaf) at (\side*1.39,\b) {$\a^{\sgn}$};
     \draw[edge line] (hj)--(leaf);
     \draw[edge line,\colour] (centre)--(leaf);
  }
}
\begin{scope}
\pgftransformxshift{5.32cm}
\def\celllabels{0,2,4,6,8,10,12,14,1,3,5,7,9,11,13,15}
\foreach \lab [count=\i from 0] in \celllabels
  \node[label text,font=\scriptsize] at (.428*\i,1.04) {$\lab$};
\node[label text] at (-.70,1.04) {$g$};
\node[label text] at (1.498,1.74) {$\sigma=+1$};
\node[label text] at (4.922,1.74) {$\sigma=-1$};
\draw[ink!60,line width=.5pt] (-.214,1.39)--(3.12,1.39)
   (3.30,1.39)--(6.634,1.39);
\foreach \a/\b in {3/.34,8/-.30,10/-.94,6/-1.58}{
  \node[label text] at (-.70,\b) {$\chi_{\a}$};
  \foreach \lab [count=\i from 0] in \celllabels{
    \pgfmathtruncatemacro{\paritybit}{mod(
        mod(\a,2)*mod(\lab,2)
      + mod(floor(\a/2),2)*mod(floor(\lab/2),2)
      + mod(floor(\a/4),2)*mod(floor(\lab/4),2)
      + floor(\a/8)*floor(\lab/8),2)}
    \ifnum\paritybit=0\relax
      \node[label text,text=teal] at (.428*\i,\b) {$+$};
    \else
      \node[label text,text=rust] at (.428*\i,\b) {$-$};
    \fi
  }
}
\draw[ink!60,line width=.5pt] (-1.05,.70)--(6.634,.70)
     (-1.05,-1.96)--(6.634,-1.96);
\draw[ink!60,densely dotted] (3.21,1.32)--(3.21,-1.96);
\end{scope}
\end{tikzpicture}
\caption{An interior block. On the left $a^\pm$ stands for
$v_{j,\chi_a,\pm}$. The two open vertices lie in the neighbouring
blocks. In every cell, the vertex with label $g$ is adjacent
to $h_j$ and to one member of each pair. The signs in column $g$ specify those
four neighbours. The dotted line separates the two $\sigma$-halves.}
\label{fig:cell}
\end{figure}

In each position selected by $\ell_i$ take the vertex of label
zero for $x_i$. The copies of $\sigma/4$ in the cells are
orthonormal. They give the columns of $J$ in
Lemma~\ref{lem:cells}, since the incidence of every added vertex
with a cell is orthogonal to $\sigma$. The zero label has
$\sigma(0)=1$, giving $J^Tx_i=\ell_i/4$.

\subsection{Marks and walks of length at most two}

The first three moments of any mark matrix $P$ give the
Gram matrix of $[P,CP]$. In particular, a linear identity in
these columns holds in every realization with those moments,
by taking the squared norm of the difference. For indicators,
sizes and intersection sizes certify disjointness and
containment. For indicators $p,q$ we call $p^TCq$ their
\emph{incidence}. It counts ordered adjacent pairs, with the
first vertex in the support of $p$ and the second in that of $q$.
Zero incidence forbids all edges between the sets.

For now omit the pendant levels and denote the joined base graph
by $C_0$. A \emph{position set} is the union over the $B$ blocks of
the cells at one fixed position, or the union of the vertices
in one of the eleven additional positions. Mark each position
set and its restrictions to the two end blocks. For each digit
of $j$ mark the subset on which that digit is one. Call an
edge within a block \emph{local} and an edge from block $j$ to
block $j+1$ \emph{forward}, orienting the latter by increasing
index only to describe the construction. On a position sending
forward edges also mark the digits of $j+1$. Use
$\lceil\log_2(B+1)\rceil$ digits, starting with digit zero. The weighted digit sums with weights $2^i$
differ by the indicator of the position set. Mark the domains
of the fixed entries using the end restrictions and differences.
The digits on each end restriction are specified by containment
or disjointness.
On a local edge inconsistent digits have zero incidence. On
a forward edge the digits of $j+1$ on the sending side have
to agree with those of $j$ on the receiving side, by the same
zero incidences. The subsets with digit zero are obtained
by subtraction.

In each cell position mark, over all blocks, every pair of
labels $\{p,n\}$ with $\sigma(p)=1,\ \sigma(n)=-1$. Include
the restrictions of these marks to the end blocks and the
fixed domains as well. The pair indicators span $\sigma^\perp$
in a cell. Indeed a vector orthogonal to all the pairs is
constant on each of the two halves, with opposite constants.
Thus the $\chi$-halves for $\chi\in\mathcal C$ and the
projections of the selected coordinates onto $\sigma^\perp$
have fixed expressions in the marks. In a selected cell the
latter projection is $e_0-\sigma/16$, where $e_0$ is the
coordinate column at label zero.

For a binary variable $\epsilon$, let $\epsilon_j$ be its value
in block $j$. For each $\chi\in\mathcal C$ form one mark by
selecting, in every block $j$, the vertex of sign $2\epsilon_j-1$
in the corresponding pair. Denote this mark by $L_{\epsilon,\chi}$. For every
sign indicator of an array entry and each $\chi\in\mathcal C$,
mark also the half of sign $2\epsilon_j-1$ in each endpoint
position, separately. Write $K_{\epsilon,\chi}$ when the position
is understood. If $K_{-,\chi}$ denotes the fixed negative half in
that position, then on the cell in block $j$, with $\chi$
viewed as a column,
\begin{equation}\label{eq:half}
             K_{\epsilon,\chi}-K_{-,\chi}=\epsilon_j\chi .
\end{equation}
All these marks are perpendicular to the copies of $\sigma$.
There are $O(b^2+b\log B)$ marks, since the restrictions to
end domains require only constantly many sets per position.

\subsection{Why the marks force the construction}

For the base verification use the same symbols for corresponding
marks and adjacency matrices in the two realizations. Write $X'$
for the graph induced by the complement of the position sets in
the competing realization, and $Y'$ for the marks corresponding
to $Y$. The position sets are pairwise disjoint, and all columns
of $Y'$ are supported on $X'$, by the zeroth moments.
Pair restrictions are forced to be intersections by containment
and size. At a vertex of a cell position let $R_{pn}$ record
membership in the pair mark $\{p,n\}$. The pointwise
linear identities in the original graph imply that at this
vertex in the competing graph we have
\[
 R_{pn}+R_{p'n'}=R_{pn'}+R_{p'n},\qquad \sum_{p,n}R_{pn}=8 .
\]
If two rows differ, they differ by a nonzero constant and are
therefore the two constant binary rows. Every other row is then
constant. Otherwise all rows are identical. In either case the
ones form one row or one column, assigning a label to the vertex.
The fixed expressions for the character halves now have their
intended pointwise meaning.

When describing positions we suppress the block index, so
the $h$ position, for example, consists of all $h_j$.
For each position set $D$ the column $C_0\one_D$ has a prescribed
linear expression in the marks. For a cell position this expression
is sixteen at the $h$ vertices, eight at each of the eight paired
positions, and the row sum of the specified block at each
neighbouring cell position, with the appropriate domain
restrictions. Array entries always give eight. On $X'$ it
is $Y'_i$ if the position supplies a vertex to $x_i$, and zero
otherwise. For a paired position the expression uses the
appropriate fixed character halves, the $h$ position and its
prescribed matching partners. For a path position it uses whole
position sets with the end exceptions. In particular, these expressions are independent of the
binary choices.

The identities for the path positions give matchings between
$h$ and $g$ and between $g$ and $k$, and one from $k$ outside
the last block to $h$ outside the first. There is a unique
start and end, since the end subsets of these positions have
size one. The digit identities increase the index by one
between triples and forbid cycles. There are $B$ triples, so
they form one path with all indices $0,\ldots,B-1$. Each cell
vertex and each paired vertex sees one $h$ of its index. Each
$h$ sees sixteen vertices of every cell position and one of
every paired position. This identifies the blocks. The zero
incidences and fixed domains enforce all the required locations
of edges.

\subhead{One copy of each label}
For the unrestricted pair mark $\{p,n\}$ in any cell position,
its image under $C_0$ is also a linear combination of marks.
At $h$ it gives two. At a paired vertex it counts the labels
in the corresponding character half. On $X'$ it gives the
appropriate $Y'_i$ if the pair contains a selected label, and
zero otherwise. A fixed block acts on $\sigma^\perp$ within
its prescribed domain. For an array block, writing $M_\tau$
for the binary block in the table for an array entry
$\tau\in\{0,+1,-1\}$, let $\epsilon_{+,j}$ and $\epsilon_{-,j}$
indicate that this entry in block $j$ is $+1$ and $-1$,
respectively. Its action on the indicator $v$ of a label pair
at the other endpoint gives
\[
 M_0v+\epsilon_{+,j}(M_+-M_0)v+
                 \epsilon_{-,j}(M_--M_0)v .
\]
The differences on $\sigma^\perp$ involve only characters in
$\mathcal C$, so \eqref{eq:half} supplies the required marks.
These linear identities hold in the constructed graph and
hence, by equality of the first three moments, in every
competing realization.

The counts at $h$ give $m_p+m_n=2$ in each cell, where $m_g$
is the multiplicity of label $g$. If a sign class were absent,
the pair count at a paired vertex would be independent of the
choice of the absent label. This contradicts the prescribed
counts, since each $\chi\in\mathcal C$ varies on either
$\sigma$-half. Thus every label occurs once.

Now consider a position set $D$ supplying a vertex of
$x_i$, and let $D_*$ be its restriction to the prescribed end
block. The identity for $C_0\one_D$ says that a vertex of $X'$
has one neighbour in $D$ if it belongs to $Y'_i$, and none
otherwise. The first moment also gives
\[
             (Y'_i)^T C_0(\one_D-\one_{D_*})=0 .
\]
Hence this neighbour lies in the correct end block. All pair
marks omitting label zero have count zero at that vertex,
so the neighbour has label zero. There is at most one selected
end for each position. For all other positions the prescribed
counts on $X'$ vanish. This recovers every edge to $X'$.

\subhead{Choices in each array}
Each $L_{\epsilon,\chi}$ has size $B$ and lies in the
corresponding two paired positions. The position identities
fix their degrees within the base, and the prescribed image
of each paired position vanishes on $X'$. The squared norm of $C_0L_{\epsilon,\chi}$ equals the sum of
the degrees of the selected vertices, since
in the original graph no two have a common neighbour. The
same equality in the competitor excludes a common neighbour because
each shared neighbour would give a positive cross term. In
particular, two selected vertices cannot share an $h_j$.
There is thus one selection per block. Incidence $B$ with the selection for
$\chi_3$ synchronizes the signs for the other characters.
Each equation $\sum_i c_i\epsilon_i=c$ is enforced by the
indicator identity, for a fixed $\chi$,
\[
   \sum_i c_iL_{\epsilon_i,\chi}
     =c\one_++\Big(\sum_i c_i-c\Big)\one_- ,
\]
where the two indicators on the right are the corresponding
paired positions. Read this identity at the positive vertex
in each block. Finally $K_{\epsilon,\chi}$ lies in its
specified cell position, has size $8B$ and has incidence
$8B$ with $L_{\epsilon,\chi}$. Each vertex of that position
sees just one member of the pair in its block. These counts
force the entire selected half.

It follows that all blocks act as prescribed on $\sigma^\perp$
by the pair identities. Each row can differ from the prescribed
row only by a multiple of $\sigma$. In a nonzero block the
prescribed row takes both zero and one on a single half, so
no nonzero multiple is possible. For a zero row the two signs
of $\sigma$ give the same conclusion. This proves the assertion
on the base graph.

\subsection{The orthogonal complement and the pendant paths}

In each block, the four characters from $\mathcal C$ in every
cell and the four differences of paired vertices span an
invariant space. The differences couple uniformly to the
corresponding characters. On an array, in the order $\chi_3,\chi_8,\chi_{10},\chi_6$,
the four character matrices are row permutations of $4D,4D,-4D$ and
$8(\one\one^T-|D|)$, respectively, where $|D|$ is taken
entrywise. Undoing the row permutations preserves the uniform
couplings, since different arrays use disjoint position sets.
Thus the restrictions to these spaces are copies of one
fixed matrix of order $O(b)$. On the orthogonal complement of
these spaces and $\im J$, the matrix and all mark projections
are fixed. Indeed all variation of the selected halves and
paired vertices is in the displayed character and difference
spaces. This proves constancy of the complementary polynomial.
The assertion about the projections of $x_i$ follows from
the end restrictions of the pair marks.

Copy every base mark to each of the two pendant levels as a
separate mark, obtaining $Z$. For a base mark $z_0$ write
$z_1,z_2$ for its copies. The identities
$Cz_2=z_1$ and $Cz_1=z_0+z_2$, together with the extra term
$z_1$ in $Cz_0$ for the position sets, force the two matchings
and exclude other incidences at the new levels. In detail,
summing over the position sets prescribes degree one towards
each adjacent level at every vertex of a matching. The same
identities carry the marks along these matchings. Removing
the levels subtracts just the Gram matrix of the base marks
from their second moment and leaves the mixed moments with $Y$
unchanged. The base verification therefore applies. Every
invariant space above acquires the two corresponding copies,
so the possible varying part of the marked resolvent still
has only $O(b)$ distinct poles, all simple.

It remains to obtain that resolvent from moments of the joined
graph. Let $Y_0$ consist of a maximal linearly independent list of
columns of $Y$, and put $F=(I-zC)^{-1}$.
The Gram matrix determines a common choice of basis. Orthogonal
compression to $(\im Y)^\perp$ removes the coupling to $X$,
because its range on the $X$ side is contained in $\im Y$.
The block inverse formula gives, extending marks by zero as needed,
\begin{equation}\label{eq:compress}
 Z^T(I-z\wh T)^{-1}Z
 =Z^TFZ-Z^TFY_0(Y_0^TFY_0)^{-1}Y_0^TFZ .
\end{equation}
For $Y=0$ the second term is omitted. Otherwise the constant
term of $Y_0^TFY_0$ is the nonsingular Gram matrix $Y_0^TY_0$,
so the inverse is regular at zero. Thus the moments on the left
are determined through the same order. In particular, with
$z=1/t$, multiplying the left side by $1/t$ gives $R_{\wh T,Z}(t)$.

Consider two allowed realizations. The fixed part of their
marked resolvents cancels in the difference. Let
$\lambda_1,\ldots,\lambda_a$ be the distinct eigenvalues of
the common matrix on one varying block with its two pendant
levels. Here $a=O(b)$. For some
matrices $C_j$, the difference of the resolvents is
$\sum_{j=1}^a C_j/(t-\lambda_j)$. Its first $a$ moments are
$\sum_j\lambda_j^i C_j$ for $0\le i<a$. The Vandermonde matrix
$(\lambda_j^i)_{0\le i<a,\,1\le j\le a}$ is invertible, so
equality of those moments forces every $C_j$ to vanish.
For $s$ total marks
the relevant integer moments have $O(b\log(2N))$ bits each
by counting walks, with $O(bs^2)$ entries. They give at most
$\exp(O(b^2s^2\log(2N)))=\exp(o(N))$ possibilities since
$s=O(b^2+b\log B)$ for fixed $k$. This proves
Lemma~\ref{lem:cells}.\hfill$\square$

\section{Encoding the substitutions and completing the proof}
\label{sec:assembly}

We prove Proposition~\ref{prop:encode}. For each mark of $X$ we
will use two words $\alpha,\beta$. The first specifies the
poles used in Lemma~\ref{lem:sep}. The second supplies the
independent scalar in that lemma. Both words must also be recoverable from an ordinary
spectrum, so each will occur on repeated paths. Only the first
word contributes path terms to the resolvent at the joining set.

\subsection{Parameters and a matrix calculation}

Return to the notation of Section~\ref{sec:sep}. With $R$ as
in \eqref{eq:R}, put
\[
 \begin{gathered}
 j=\lfloor 10^{-5}\log_2 N\rfloor,\qquad
 g=2^j,\qquad L=5^j,\qquad d_0=g^7,\qquad q=gd_0,\\
 B=\lceil R/q\rceil,\qquad r=qB .
 \end{gathered}
\]
A \emph{word} is a sequence of $r$ symbols from $[g]$ split into
$B$ consecutive blocks of length $q$. Each block is a concatenation
of $d_0$ permutations of $[g]$. The number of choices is
\begin{equation}\label{eq:K}
             K=(g!)^{r/g}=\exp((1+o(1))r\log g),
             \qquad r\sim R .
\end{equation}
In particular $B\to\infty$ and $\log K\asymp R\log N$.
There are $2k$ words, denoted by $\alpha_i,\beta_i$ for
$1\le i\le k$. We choose $2k$ indexed words $\alpha_i,\beta_i$ ($1\le i\le k$),
allowing repetitions among the underlying sequences.
When working with a single pair, we omit the subscript $i$. We build a matrix $S$ as in Section~\ref{sec:cells}, with
bipartite pieces of the form
$\left(\begin{smallmatrix}0&A\\ A^T&0\end{smallmatrix}\right)$.
We call $A$ the signed biadjacency matrix of the piece and
write $a,c$ for its numbers of rows and columns, with $a\le c$.
Set
\[
             \tau=t^2-1,\qquad u=t-t/\tau,\qquad y=u^2/16.
\]
On the three copies of the invariant space in
Lemma~\ref{lem:cells} the adjacency is $\wh{\,4S\,}$.
Elimination of the two pendant levels gives $\tau^{a+c}$
and replaces $t$ by $u$ on the base. Eliminating the column
side of the bipartite piece gives its characteristic polynomial
and the block of its resolvent on the row side, respectively,
as
\begin{equation}\label{eq:gram}
 \tau^{a+c}u^{c-a}16^a\det(yI-AA^T),\qquad
             \frac{u}{16}(yI-AA^T)^{-1}.
\end{equation}
We can thus work with the smaller matrix $AA^T$.

\subhead{Realizing entries of the Gram matrix}
For each nonnegative integer $h=O_k(L)$ there is a square matrix $W_h$
of order $d_0$ with entries $0,\pm1$ and $W_hW_h^T=hI$.
We call $h$ the weight of the matrix. Use the zero matrix
for $h=0$. Otherwise start with $[1]$ for the leading binary
digit of $h$ and process the remaining digits from left to right. A tensor product with
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
doubles the weight. If the next digit is one, follow this by replacing
$W$ by
$\left(\begin{smallmatrix}I&W\\-W^T&I\end{smallmatrix}\right)$
to add one to the weight. The order is a power of two at most
$4h^2$, which is at most $d_0$ for large $N$ since $25<2^7$.
Since $d_0$ is also a power of two, take direct sums to reach
order $d_0$.

On new columns, putting $W_h$ on a group of $d_0$ rows adds
$hI$ to its diagonal block in $AA^T$. Putting $W_h$ and
$\pm W_h$ on the same columns for two groups adds $hI$ to both
diagonal blocks and $\pm hI$ between them. Each such operation
uses a fresh set of columns. These rules keep the number of
columns per block of order $q$, even for weights of order $L$.

Start with $d_0$ copies of $1,\ldots,g$ in order within one
block. To apply the rules, group together all $d_0$ occurrences
of each symbol, keeping the copy index in order. To realize a
word, permute the rows within each copy, simultaneously for
all coordinates of the construction using that word. Regard
the rows and the fresh columns used for the rules as one
rectangular array per piece, including its zero entries.
The indicator of either sign is linear in the entries of the
row permutation matrix because the array being permuted is
fixed. The same permutation variables are used in all pieces
that must agree. All remaining columns, specified separately
below, have fixed entries. The binary variables consist only
of the permutations and their sign indicators, so a list of
words specifies every variable.

\subsection{Recording both words on paths}

Assign the $2k$ word indices distinct offsets
$c_\gamma\in\{4L,8L,\ldots,8kL\}$, independently of the
sequences chosen. We use $\gamma$ for an indexed word. In each block take one
extra row followed by the $q$ rows of the word. In $AA^T$
supply each symbol row with diagonal contribution
$c_\gamma+\gamma_i$ by the preceding rule. Give the extra row
weight $c_\gamma$ using that many fixed private unit columns.
For every consecutive pair of rows, including across boundaries,
put a one in both rows on a new fixed column. A boundary column
belongs to the earlier block. In the last block reserve the corresponding column
and fill it with zeros. The resulting Gram matrix $D^{\mathrm{path}}_\gamma$ is tridiagonal
with adjacent entries one. It has order $a=r+B$. Its spectrum
lies in $[c_\gamma,c_\gamma+g+4]$, since the shared columns
contribute a positive semidefinite matrix of norm at most four.

For $0\le l\le a$ let $k_l(y)$ be the characteristic polynomial
of the matrix obtained from $D^{\mathrm{path}}_\gamma$ by deleting
its first $l$ rows and columns. Set
$k_a=1$, $k_{a+1}=0$. Write $d_1,\ldots,d_a$ for the diagonal entries of
$D^{\mathrm{path}}_\gamma$. For $0\le l<a$ we have
\begin{equation}\label{eq:path}
 k_l=(y-d_{l+1})k_{l+1}-k_{l+2},\qquad
 A_\gamma=k_0,\qquad B_\gamma=k_0-k_1 .
\end{equation}
Thus $A_\gamma$ is the characteristic polynomial of
$D^{\mathrm{path}}_\gamma$, and $B_\gamma$ is that of
$D^{\mathrm{path}}_\gamma+e_1e_1^T$, obtained by adding one private
unit column at the first row. Both spectra lie in the same stated interval,
since the first row is an extra row and has only one path
neighbour. We refer to these as the two path types and use
$10k+10$ copies of each type for each indexed word.

The recurrence proves that $k_0$ and $k_1$ are coprime.
Thus rank-one interlacing gives strictly alternating simple
roots of $A_\gamma,B_\gamma$, starting with a root of $A_\gamma$.
Conversely, successive polynomial divisions starting with
$A_\gamma,A_\gamma-B_\gamma$ recover the whole diagonal, since
the quotient in \eqref{eq:path} is $y-d_{l+1}$. Subtracting
the known offsets and path contributions gives the word over
any field in which $1,\ldots,g$ are distinct.

For a monic polynomial $f\in\Z[y]$ and an indexed word $\alpha$ put
\[
            f^\sharp(t)=(4\tau)^{2\deg f}f(y),\qquad
            D_\alpha=A_\alpha^\sharp B_\alpha^\sharp .
\]
The polynomial $f^\sharp$ is monic and integral, since
$y=t^2(t^2-2)^2/(16\tau^2)$. Choose a prime $g<p<2g$ by
Bertrand's postulate. For any nonzero $T\in\F_p[t]$ of degree
at most $C_1N$, a uniformly chosen word satisfies
\begin{equation}\label{eq:divbound}
        \Pr_\alpha\{\overline D_\alpha\mid T\}
                \le 4^{\deg T}/K\le p^{-r/2}.
\end{equation}
Indeed each of the two factors has at most $2^{\deg T}$ choices
as a monic divisor of $T$. With their degrees known, substitution
of the nonconstant rational function $y$ is injective modulo $p$,
so the factors recover the word by \eqref{eq:path}. The second
inequality follows from \eqref{eq:K}, since $N=o(r\log g)$
and $\log p\sim\log g$.

\subsection{A scalar from products of quaternions}

We use the case $p=5$ of the reduced-word construction of
Lubotzky, Phillips and Sarnak \cite[Lemma~3.1]{LPS}.
In the quaternion algebra with
$\mathrm i^2=\mathrm j^2=\mathrm k^2=\mathrm i\mathrm j\mathrm k=-1$,
an integral quaternion has integer coordinates in the basis
$1,\mathrm i,\mathrm j,\mathrm k$. Conjugation negates the last
three coordinates, and the squared norm $v\bar v$ is the sum of
the four squared coordinates. Label the $g$ symbols
by all products of length $j$ of the two integral quaternions
$1+2\mathrm i$ and $1+2\mathrm j$. Each has squared norm $L$.

For completeness, distinct strings of a fixed length in these
two letters have distinct products. Work modulo five in the
four-dimensional quaternion algebra. The image of left
multiplication by either letter is annihilated by its conjugate.
The two images have zero intersection, since the difference
of the conjugates has squared norm eight, hence is invertible.
The image of either letter also meets the kernel of either
letter trivially, since the difference of a conjugate and a
letter has squared norm eight or sixteen. Starting with the last letter and multiplying successively
on the left, we therefore obtain a nonzero residue at every
step. The residue of the product lies in exactly one of the two
images, which identifies the first letter. Cancel over the real quaternions
and repeat.

Let $v$ be the product of the symbol quaternions along $\beta$
in order and let $M(v)$ be the matrix of left multiplication
in the basis $1,\mathrm i,\mathrm j,\mathrm k$. The $K$ products
are distinct because the strings have a fixed division into
symbols. For some $a\in\{1,2,3,4\}$ the coordinate
\[
                          z=e_a^TM(v)e_1
\]
therefore takes at least $K^{1/4}$ different integer values.
Retain one word per value and sample $\beta$ uniformly from
these representatives. Then $z$ is uniform on the set of values.

To realize this coordinate, use a Gram matrix on $2r$ layers
of dimension four, that is, $2r$ consecutive groups of four
coordinates. Its diagonal blocks are $wI_4$ with
$w=(8k+4)L$. Its successive upper off-diagonal blocks are
\[
              M(v_1),I_4,M(v_2),I_4,\ldots,I_4,M(v_r),
\]
where $v_1,\ldots,v_r$ are the symbol quaternions. Use the
shared-column rule for the sixteen entries of a symbol matrix,
grouping equal symbols within each block. Each row and each
column has sum of absolute values at most $2\sqrt L$ by
Cauchy--Schwarz. For each coordinate and symbol, use the private-column rule
to raise its diagonal contribution to $w-1$. The identity links use fixed unit columns shared by the
corresponding coordinates of consecutive layers, with private
units at the two ends. This gives diagonal $w$ everywhere.

Since $M(v_i)M(v_i)^T=LI_4$, successive orthogonal changes of
basis in the layers reduce the matrix to four copies of the
scalar tridiagonal matrix with diagonal $w$ and successive
links $\sqrt L,1,\ldots,1,\sqrt L$. Its eigenvalues lie
within $2\sqrt L$ of $w$ and miss all the path intervals.
Let $Q(y)$ be its characteristic polynomial and $P_*(y)$ the
characteristic polynomial after deleting either end, equal
by reversal. The end-to-end cofactor is the product of the
links, $L^{r/2}$. To see the order of multiplication, write
each upper block as $s_i O_i$, with $s_i>0$ and $O_i$ orthogonal.
Choose bases $U_1=I_4$ and $U_{i+1}=O_i^TU_i$, so that
$U_i^T(s_i O_i)U_{i+1}=s_i I_4$. Returning to the original
bases changes the upper right numerator to
$L^{r/2}U_1U_{2r}^T=M(v_1)\cdots M(v_r)=M(v)$. Selecting coordinate
$a$ on the left and coordinate one on the right therefore
gives the quadratic form of the resolvent
\begin{equation}\label{eq:chain}
                         (2P_*+2z)/Q
\end{equation}
on the sum of the two selected coordinates. All these formulas
are rational over $\Q$, as is also clear from the tridiagonal
recurrence, which uses the squares of the links.

\subsection{Assembly at the prescribed order}

Use a separate path construction for each of the $2k$ words and
one chain for each $\beta_i$. The chains and paths constitute
disjoint pieces of $S$. In $\ell_i$ select the two chain positions
from \eqref{eq:chain} and the first row of one $\alpha_i$ path of
each type. The $4k$ selected within-block positions are pairwise distinct.

We check the size and indexing conditions in
Section~\ref{sec:cells}. In each block the rows of a piece
number $O(q)$. There are $O_k(g)$ uses of the rule with $d_0$
columns, since the number per symbol is bounded. The extra row
costs $O_k(L)=O_k(q)$ columns, and all fixed links use $O_k(q)$
columns. A column for a link across a boundary belongs to the
earlier block. It meets the last row there and the first row
of the next block, with separate columns for separate coordinates.
These are distinct within-block positions. In the last block leave a path boundary column empty and
use each chain boundary column for the required end unit.
Use separate private columns for first-row corrections.
Thus no position pair is used twice. Padding with zero columns
if needed gives the same sizes throughout, with $a\le c$ in
\eqref{eq:gram}. All these positions together give
$b=O_k(q)\le N^{1/10000}$ and $bB=O_k(R)=o(N)$.

Apply Lemma~\ref{lem:cells}. The number $s$ of marks in $[Z,Y]$
is $O_k(b^2+b\log B)=O(N^{1/5000})$ and is independent of the
words. For input order $M$ let $h(M)$ be the number of cliques
in \eqref{eq:parameters} with this $s$. Choose
\[
 m=\left\lfloor N-|\wh T|-6s-\tfrac32 h(N)N^{9/10}\right\rfloor,
              \qquad M=m+|\wh T| .
\]
Since $h(N)=O(N^{1/250})$,
we have $N-m=O_k(R)$ and $M\sim m\sim N$.
In particular $s\le d=\lfloor M^{1/1000}\rfloor$ and $d/b\to\infty$.

For $(X,Y)\in\B$, join $X$ to $\wh T$ as in
Lemma~\ref{lem:cells}, forming $C$ of order $M$. Its
off-diagonal coupling has norm $O_k(\sqrt N)$ since each $x_i$
has four entries equal to one. Also $\norm{\wh T}=O(b)$.
These facts, $M-m=o(m)$ and \eqref{eq:dense} for $X$ give
the edge and eigenvalue estimates in \eqref{eq:dense} for $C$.
Elimination of the pendant levels in triples at $-1$ gives
$|f_C(-1)|=|f_X(-1)|=1$, because the inverse on the base of
$I+\wh T$ is zero and its determinant has absolute value one.
Thus Lemma~\ref{lem:read} applies to $C$ with the marks $[Z,Y]$.

The required sum of the clique orders is
$N-M-6s=(3/2+o(1))h(M)M^{9/10}$, since $h(M)/h(N)\to1$.
The sum of the unrounded values in \eqref{eq:grid} is continuous
in $P$ and is $h(M)P+o(h(M)M^{9/10})$ throughout its range.
Choose $P$ to make the sum correct. Round up as many nonintegral
entries as the sum of the fractional parts, an integer, and round
the others down. Fix the sizes once and for all, before choosing
any words or any member of $\B$.

Let $D$ denote the attachment of Lemma~\ref{lem:read}, and
write $\omega=(\alpha_i,\beta_i)_{i=1}^k$ for the list of
indexed words. Removing $X$ leaves
a graph $G_\omega$ consisting of $\wh T$ and $D$ joined by
the marks $Z$. Use $w_i^Y$ for the vertex assigned to $Y_i$ in
Lemma~\ref{lem:read}, and $w_a^Z$ for the one assigned to the $a$th column $Z_a$
of $Z$. Put $U_i=x_i\cup\{w_i^Y\}$, identifying each indicator
with its support. These sets are nonempty and disjoint.
Write $U$ for the matrix of their indicator columns.
The graph in Figure~\ref{fig:assembly} is precisely
$(X,Y)\star(G_\omega,U)$. It is connected since some mark of
$Z$ links $\wh T$ to $D$ and every component of $X$ meets a
mark by \eqref{eq:generate}.

\begin{figure}
\centering
\tikzset{contact subset/.style={mark set,minimum width=13.8mm,minimum height=9.6mm,
          font=\small,text=teal},
  group brace/.style={draw=ink,line width=.55pt,decorate,
      decoration={brace,amplitude=5.5pt}}}
\begin{tikzpicture}
\draw[region] (0,-1.03) rectangle (3.17,1.03);
\draw[region] (4.61,-1.03) rectangle (9.50,1.03);
\draw[region] (10.94,-1.03) rectangle (14.12,1.03);
\node[text=ink] at (.58,.56) {$X$};
\node[text=ink] at (7.055,.56) {$\wh T$};
\node[text=ink] at (12.53,.56) {$D$};
\node[contact subset] (y) at (1.97,-.18) {$Y_i$};
\node[contact subset] (x) at (5.82,-.18) {$x_i$};
\node[contact subset] (z) at (8.29,-.18) {$Z_a$};
\node[point,draw=rust,fill=rust] (wz) at (11.74,-.18) {};
\node[point,draw=rust,fill=rust] (wy) at (13.21,-.18) {};
\node[label text] at (11.74,.30) {$w_a^Z$};
\node[label text] at (13.21,.30) {$w_i^Y$};
\draw[new edge] (y.east)--(x.west) (z.east)--(wz);
\draw[bridge,line width=.95pt,rounded corners=7pt] (y.south)--(1.97,-2.67)
             --(14.83,-2.67)--(14.83,-.18)--(wy);
\draw[group brace] (0,1.23)--(9.50,1.23);
\node[label text] at (4.75,1.80) {$C$};
\draw[group brace] (14.12,-1.23)--(4.61,-1.23);
\node[label text] at (9.365,-1.87) {$G_\omega$};
\end{tikzpicture}
\caption{The three joins, shown for representative indices $i,a$.
Each line denotes all edges between its endpoints, treating a
vertex as a singleton. The dashed line joins $Y_i$ to $w_i^Y$.
The sets $x_i$ and $Z_a$ in $\wh T$ may overlap.
Deleting $D$ leaves $C$, while deleting $X$ leaves $G_\omega$
with marks $U_i=x_i\cup\{w_i^Y\}$.}
\label{fig:assembly}
\end{figure}
\subsection{Identifying the attachment in a cospectral graph}

\begin{lemma}\label{lem:words}
Let $(X,Y)\in\B$ and let $\omega=(\alpha_i,\beta_i)_{i=1}^k$,
where each $\alpha_i$ and $\beta_i$ may be any of the $K$ words.
Every graph cospectral with $(X,Y)\star(G_\omega,U)$ is of
the form $(X',Y')\star(G_\omega,U)$ for some $(X',Y')\in\A$.
\end{lemma}

\begin{proof}
First apply Lemma~\ref{lem:read} and then
Lemma~\ref{lem:cells}. They give the prescribed form with a
possibly different list of words and a remaining graph $X'$
of order $m$.
The moments of $Y$ on $X$ through order two agree with their
counterparts on $X'$. Indeed only the second moment changes
upon passage from $X$ to $C$, increasing by the known matrix
$(Y^TY)\diag(x_i^Tx_i)(Y^TY)$. Moreover \eqref{eq:compress}
and $d/b\to\infty$ give the same $R_{\wh T,Z}$ for both graphs.

In $G_\omega$ the direct sum of the three copies of $\im J$ remains invariant,
since all links to the added vertices use $Z$. On its
orthogonal complement let $F_0$ denote the characteristic
polynomial and $H$ the resolvent evaluated at the projections
of $U$. The two realizations have the same $F_0$ and $H$.
To see this, let $V$ be the matrix with columns
$e_{w_a^Z}$ in the vertex coordinates of $D$, in the order
of the columns of $Z$. Eliminating the complementary part of $\wh T$ leaves
\[
                         tI-D-VR_{\wh T,Z}V^T.
\]
The eliminated determinant is fixed by Lemma~\ref{lem:cells}.
The complementary projections of $x_i$ are fixed linear
combinations of $Z$, so the same Schur complement and the
block inverse formula give all entries of $H$. In particular,
as $\omega$ varies, there are only $\exp(o(N))$ possible $H$.

On the invariant space, different marks use disjoint pieces.
From \eqref{eq:gram}, \eqref{eq:path} and \eqref{eq:chain} we
obtain, writing $G=G_\omega$,
\begin{equation}\label{eq:contact}
 \begin{aligned}
 R_{G,U}&=H+\diag(h_1,\ldots,h_k),\\
 h_i&=\frac{u}{256}
 \left(\frac{k_1}{A_{\alpha_i}}+\frac{k_1}{B_{\alpha_i}}
                      +\frac{2P_*+2z_i}{Q}\right).
 \end{aligned}
\end{equation}
The polynomials in parentheses are evaluated at $y$, and $k_1$
refers to the path of $\alpha_i$. Here $z_i$ is the coordinate
selected for $\beta_i$ in \eqref{eq:chain}. The factor $1/256$
includes
the squared projection factor $1/16$ from Lemma~\ref{lem:cells}.
For large positive $t$ the matrix $H$ has nonnegative diagonal
by positive definiteness. Its off-diagonal entries are those
of $R_{G,U}$, hence nonnegative, and $H=O(1/t)$ at infinity.

It remains to recover the word-dependent factors. Write
$\mathcal R=f_{(X,Y)\star(G,U)}/f_G$, and define $\mathcal R'$
analogously using the competing graph and its own current
attachment. Every finite pole of either function has order at most $k$.
Indeed in \eqref{eq:join} the resolvent has only simple poles
and the determinant has degree at most $k$ in the entries of $R_{G,U}$, since
$YR_{G,U}Y^T$ has rank at most $k$ and the determinant lemma
reduces the update to a determinant of order $k$. On the original side the
order of a zero of $\mathcal R$ is at most $3k$. Every
eigenspace of $X$ has dimension at most $k$ by
\eqref{eq:generate}, and the cross edges change $X\oplus G$
by a matrix of rank at most $2k$. Thus at any eigenvalue
the multiplicity in the joined graph is at most the
multiplicity in $G$ plus $k+2k$. Subtracting the latter
multiplicity from the former gives the order of $\mathcal R$
at that point.

Divide the common characteristic polynomial by $F_0$ and all
fixed factors in \eqref{eq:gram}, including the chain factors.
In the original graph the result is the rational function
\begin{equation}\label{eq:words}
                   \mathcal R\prod_\gamma
                   (A_\gamma(y)B_\gamma(y))^{10k+10}.
\end{equation}
The product runs over the $2k$ word indices. The competing
graph gives the same expression with its own words and
$\mathcal R'$. The offsets make the intervals of different
indices disjoint. Each positive path root has
a preimage with $t>\sqrt2$, $u>0$ and $dy/dt\ne0$, since
$du/dt=1+(t^2+1)/(t^2-1)^2>0$. At such a preimage a path root
in the competitor gives order at least $9k+10$ in
\eqref{eq:words}. This exceeds $3k$, so it must be a path root
in the original. The numbers of distinct roots agree in each
interval. Strict alternation recovers the two monic polynomials
separately. The divisions in \eqref{eq:path} recover all words,
including every $\beta_i$. All binary choices are now known,
so the ordered attachment agrees up to isomorphism.

Finally, $R_{G,U}$ is regular at $t=\pm1$ and
$R_{G,U}(\pm1)=0$. Indeed, on the attachment of
Lemma~\ref{lem:read} the inverse block at \emph{all} joining
vertices vanishes there, after omitting the clique differences.
Eliminating this attachment therefore leaves $tI-\wh T$
unchanged at both values, with zero mixed inverse block between
the joining vertices and $\wh T$. The inverse on the base of
$tI-\wh T$ vanishes by the same triple calculation. Taking regular values in
\eqref{eq:join} now gives $\mathcal R(\pm1)=f_X(\pm1)$ and
the same values for $X'$. Thus \eqref{eq:data} agrees and
$(X',Y')\in\A$.
\end{proof}

\subsection{Choosing a single attachment}

For $t$ on each of the three components of
$\R\setminus\{-1,1\}$ the function $u$ increases from $-\infty$
to $+\infty$. Each positive path root therefore has six simple
preimages under $y$. There are no additional roots at $\pm1$
in $f^\sharp$, as is seen by clearing the denominator.
Interlacing and coprimality in \eqref{eq:path} imply that all
roots of $D_{\alpha_i}$ are simple poles of $h_i$. Indeed $u$ is finite and nonzero there, $k_1$ is coprime to
both path polynomials and their roots are disjoint. In the
notation of Lemma~\ref{lem:sep}, $h_{\alpha_i}$ is obtained
from \eqref{eq:contact} by setting $z_i=0$.

The coefficient $J(t)=u/(128Q(y))$ is not identically
zero and is regular at these poles, since the chain
spectrum misses the path intervals. By \eqref{eq:K} and
\eqref{eq:divbound}, the hypotheses of Lemma~\ref{lem:sep}
hold with some fixed $\kappa>0$ when $\alpha_i$ is uniform
among all words and $\beta_i$ uniform among the retained words.
For example, $\kappa=10^{-6}$ works, since
$\log(K^{1/4})\sim (10^{-5}/4)R\log N$. Take these choices
independently at every $i$.

For each possible $H$ form the set $S_H$ of distinct coefficient
lists of \eqref{eq:poly} over all $(X,Y)\in\A$. It has at most
$2^{\binom m2+km}\le e^{N^2}$ elements. We check the common
denominator and coefficient bit length requirements. The resolvent of $G$ has
denominator $f_G$ and polynomial bit lengths by the cofactor
formula. Each term on the right of \eqref{eq:contact} has a
presentation of degree $O_k(N)$ and polynomial bit length by
the displayed recurrences and the bound $|z_i|\le L^{r/2}$.
Subtracting gives such a presentation for $H$. In the determinant
\eqref{eq:poly} at most $k$ factors of $H+\diag(\mathbf s)$ occur
in any term after expansion by minors, because the update factors
through $k$ columns. Hence a fixed power of a common denominator
for $H$ suffices, independently of $X,Y$. At each of the $k$
substitutions a common denominator can again be cleared, and
the resulting degrees remain $O_k(N)$ with polynomial bit
lengths. This fixes the constant $C_1$ in \eqref{eq:div}.

The matrix $H$ in \eqref{eq:contact} may depend on the same words
as the functions $h_i$. We therefore estimate the loss for
each fixed possible $H$ before choosing the words. Write
$L_H(\omega)$ for the drop in the number of distinct lists
in $S_H$ after all $k$ substitutions. Applying
Lemma~\ref{lem:sep} successively to each fixed $S_H$ and
summing over the $\exp(o(N))$ possible values of $H$ gives,
for some $a>0$,
\[
 \E_\omega L_{H(\omega)}(\omega)
       \le \sum_H\E_\omega L_H(\omega)
       \le e^{-aN\sqrt{\log N}}|\A|.
\]
Fix a choice of $\omega$ for which the loss is at most this
bound. Use the corresponding $H$ and the same attachment $(G_\omega,U)$ for
every input.

A fibre of size $j\ge2$ of the substitution map on $S_H$
contributes $j-1$ to the loss. Since $j\le2(j-1)$, at most
$2e^{-aN\sqrt{\log N}}|\A|$ lists lie in nonsingleton fibres.
By Lemmas~\ref{lem:coeff} and~\ref{lem:gram}, a list coming
from a member of $\B$ represents no other marked type in $\A$.
We can therefore discard all members of $\B$ whose lists lie
in nonsingleton fibres at a cost of at most
$2e^{-aN\sqrt{\log N}}|\A|$ types.

Take a remaining $(X,Y)$. Lemma~\ref{lem:words} expresses any
graph cospectral with $(X,Y)\star(G_\omega,U)$ as
$(X',Y')\star(G_\omega,U)$ with $(X',Y')\in\A$. By
\eqref{eq:join} the two lists have the same image under
substitution. The fibre is a singleton, so the lists agree and
the two marked graphs are isomorphic. This isomorphism extends
by the identity on $G_\omega$. Thus the joined graph is DS.
If two surviving types gave the same spectrum, division by the
same $f_{G_\omega}$ in \eqref{eq:join} would put their lists in
the same fibre. Hence different surviving types give different
spectra. We have proved
\[
                D_N\ge |\B|-2e^{-aN\sqrt{\log N}}|\A|.
\]
Taking any $0<c<a$ proves Proposition~\ref{prop:encode} and
completes the proof of Theorem~\ref{thm:count}.\hfill$\square$


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt plus .4pt minus .2pt}

\bibitem{BE}
P.~Borwein and T.~Erd\'elyi,
\emph{Polynomials and polynomial inequalities},
Graduate Texts in Mathematics, vol.~161, Springer, New York, 1995.

\bibitem{BS}
A.~E.~Brouwer and E.~Spence,
\emph{Cospectral graphs on 12 vertices},
Electron. J.~Combin. \textbf{16} (2009), no.~1, \#N20, 3~pp.

\bibitem{CS}
L.~Collatz and U.~Sinogowitz,
\emph{Spektren endlicher Grafen},
Abh. Math. Sem. Univ. Hamburg \textbf{21} (1957), 63--77.

\bibitem{CTV}
K.~P.~Costello, T.~Tao and V.~Vu,
\emph{Random symmetric matrices are almost surely nonsingular},
Duke Math. J. \textbf{135} (2006), 395--413.

\bibitem{DeVos}
M.~DeVos,
\emph{Are almost all graphs determined by their spectrum?}
Open Problem Garden, posted 26 March 2013.

\bibitem{Godsil}
C.~Godsil,
\emph{Controllable subsets in graphs},
Ann. Comb. \textbf{16} (2012), 733--744.

\bibitem{GM}
C.~D.~Godsil and B.~D.~McKay,
\emph{Constructing cospectral graphs},
Aequationes Math. \textbf{25} (1982), 257--268.

\bibitem{GR}
C.~Godsil and G.~Royle,
\emph{Algebraic graph theory},
Graduate Texts in Mathematics, vol.~207, Springer, New York, 2001.

\bibitem{GP}
Hs.~H.~G\"unthard and H.~Primas,
\emph{Zusammenhang von Graphentheorie und MO-Theorie von Molekeln mit Systemen konjugierter Bindungen},
Helv. Chim. Acta \textbf{39} (1956), 1645--1653.

\bibitem{GK}
L.~Guth and N.~H.~Katz,
\emph{Algebraic methods in discrete analogs of the Kakeya problem},
Adv. Math. \textbf{225} (2010), 2828--2839.

\bibitem{Haemers}
W.~H.~Haemers,
\emph{Are almost all graphs determined by their spectrum?}
Notices S.~Afr. Math. Soc. \textbf{47} (2016), 42--45.

\bibitem{HS}
W.~H.~Haemers and E.~Spence,
\emph{Enumeration of cospectral graphs},
European J.~Combin. \textbf{25} (2004), 199--211.

\bibitem{Hoeffding}
W.~Hoeffding,
\emph{Probability inequalities for sums of bounded random variables},
J.~Amer. Statist. Assoc. \textbf{58} (1963), 13--30.

\bibitem{JN}
C.~R.~Johnson and M.~Newman,
\emph{A note on cospectral graphs},
J.~Combin. Theory Ser. B \textbf{28} (1980), 96--103.

\bibitem{KSS}
H.~Kaplan, M.~Sharir and E.~Shustin,
\emph{On lines and joints},
Discrete Comput. Geom. \textbf{44} (2010), 838--843.

\bibitem{KK}
I.~Koval and M.~Kwan,
\emph{Exponentially many graphs are determined by their spectrum},
Quart. J.~Math. \textbf{75} (2024), 869--899.

\bibitem{LATWZ}
L.~Lin, L.~E.~Allem, V.~Trevisan, W.~Wang and H.~Zhang,
\emph{A family of graphs that are DGS but not DS},
Linear Algebra Appl. \textbf{728} (2026), 283--294.

\bibitem{LHWL}
F.~Liu, Q.~Huang, J.~Wang and Q.~Liu,
\emph{The spectral characterization of $\infty$-graphs},
Linear Algebra Appl. \textbf{437} (2012), 1482--1502.

\bibitem{Lu}
Z.~Lu,
\emph{Integral saturation of adjacency--degree lattices}.
Preprint (2026), \href{https://arxiv.org/abs/2611.01838v1}{\mbox{arXiv:2611.01838v1}}.

\bibitem{LPS}
A.~Lubotzky, R.~Phillips and P.~Sarnak,
\emph{Ramanujan graphs},
Combinatorica \textbf{8} (1988), 261--277.

\bibitem{LVW}
N.~Lvov and A.~Van Werde,
\emph{On the satisfaction frequency of spectral characterization conditions}.
Preprint (2026), \href{https://arxiv.org/abs/2603.26932v1}{\mbox{arXiv:2603.26932v1}}.

\bibitem{Lyons}
R.~Lyons,
\emph{Determinantal probability measures},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{98} (2003), 167--212.

\bibitem{OT}
S.~O'Rourke and B.~Touri,
\emph{On a conjecture of Godsil concerning controllable random graphs},
SIAM J.~Control Optim. \textbf{54} (2016), 3347--3378.

\bibitem{Schwenk}
A.~J.~Schwenk,
\emph{Almost all trees are cospectral},
in \emph{New directions in the theory of graphs}
(F.~Harary, ed.), Academic Press, New York, 1973, pp.~275--307.

\bibitem{Shitov}
Y.~Shitov,
\emph{The range of $0$--$1$ determinants is large}.
Preprint (2025), \href{https://doi.org/10.13140/RG.2.2.32216.35842}{\nolinkurl{doi:10.13140/RG.2.2.32216.35842}}.

\bibitem{DH03}
E.~R.~van Dam and W.~H.~Haemers,
\emph{Which graphs are determined by their spectrum?}
Linear Algebra Appl. \textbf{373} (2003), 241--272.

\bibitem{DH09}
E.~R.~van Dam and W.~H.~Haemers,
\emph{Developments on spectral characterizations of graphs},
Discrete Math. \textbf{309} (2009), 576--586.

\bibitem{VBVW}
N.~Van de Berg and A.~Van Werde,
\emph{Are sparse graphs typically determined by their spectrum?}
Preprint (2026), \href{https://arxiv.org/abs/2602.22757v1}{\mbox{arXiv:2602.22757v1}}.

\bibitem{Vu}
V.~H.~Vu,
\emph{Recent progress in combinatorial random matrix theory},
Probab. Surv. \textbf{18} (2021), 179--200.

\bibitem{Wall}
C.~T.~C.~Wall,
\emph{Quadratic forms on finite groups, and related topics},
Topology \textbf{2} (1963), 281--298.

\bibitem{Wang13}
W.~Wang,
\emph{Generalized spectral characterization of graphs revisited},
Electron. J.~Combin. \textbf{20} (2013), no.~4, \#P4, 13~pp.

\bibitem{Wang}
W.~Wang,
\emph{A simple arithmetic criterion for graphs being determined by their generalized spectra},
J.~Combin. Theory Ser. B \textbf{122} (2017), 438--451.

\bibitem{Wang21}
W.~Wang,
\emph{On the Smith normal form of walk matrices},
Linear Algebra Appl. \textbf{612} (2021), 30--41.

\bibitem{WW}
W.~Wang and W.~Wang,
\emph{Haemers' conjecture: an algorithmic perspective},
Exp. Math. \textbf{34} (2025), 147--161.

\bibitem{WXa}
W.~Wang and C.-X.~Xu,
\emph{A sufficient condition for a family of graphs being determined by their generalized spectra},
European J.~Combin. \textbf{27} (2006), 826--840.

\bibitem{WXb}
W.~Wang and C.-X.~Xu,
\emph{An excluding algorithm for testing whether a family of graphs are determined by their generalized spectra},
Linear Algebra Appl. \textbf{418} (2006), 62--74.

\bibitem{WZ}
W.~Wang and D.~Zhao,
\emph{Almost all graphs have no cospectral mate with fixed level}.
Preprint (2025), \href{https://arxiv.org/abs/2509.05781v1}{\mbox{arXiv:2509.05781v1}}.

\bibitem{WZmulti}
W.~Wang and D.~Zhao,
\emph{Graph isomorphism and multivariate graph spectrum},
Adv. in Appl. Math. \textbf{173} (2026), 102994.

\bibitem{Xiang}
Z.~Xiang,
\emph{Almost all graphs are determined by their generalized spectrum}.
Preprint (2026), \href{https://arxiv.org/abs/2610.11047v2}{\mbox{arXiv:2610.11047v2}}.

\bibitem{Zhao}
D.~Zhao,
\emph{Almost all graphs have no cospectral mates with height relative small to its order}.
Preprint (2026), \href{https://arxiv.org/abs/2604.02165v2}{\mbox{arXiv:2604.02165v2}}.

\end{thebibliography}
\end{document}